\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\sh}{\partial^-}
\newcommand{\spr}{\operatorname{spr}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pm}{\mathcal P_m}
\newcommand{\Vset}{\mathcal V}
\newcommand{\eps}{\varepsilon}
\title{Symmetric chain decompositions of rectangles\\ of fixed height}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdftitle={Symmetric chain decompositions of rectangles of fixed height},
  pdfauthor={Zhenyu Sun}}
\begin{document}
\maketitle

\begin{abstract}
For each fixed $m$, the partitions in an $m$ by $n$ rectangle admit a
symmetric chain decomposition for all sufficiently large $n$. For
$m\ge3$ there is a constant $c_m>0$ with the following property.
Given any $0\le R\le c_m n$, prescribe an arbitrary bijection between
ranks $R$ and $mn-R$. The number of symmetric chain decompositions
of the intervening ranks, including their boundaries, that induce
this bijection is $\exp(\Theta_m(n^m))$, uniformly in the prescription.
In particular, the count for the whole rectangle settles Dorward's
conjecture for rectangular partition lattices.

We track how many endpoint pairs remain fixed as chains are extended
toward the two ends of the lattice. In a band of partitions with nearly equal parts,
local cycles allow us to permute a positive fraction of the endpoints
up to parity. A cut formula expresses the least number of pairs inherited in one
step in terms of two upper shadows. A sharp bound for these shadows
makes the number of fixed pairs vanish at a distance still linear
in $n$ from either end.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Adding one cell at a time to a Young diagram gives a path through
successive ranks of Young's lattice. In a rectangle one can choose
the next cell for every diagram below the middle in such a way that
no two paths coalesce. Turning the rectangle upside down gives the
same assertion for paths descending from the top. There is a
compatibility problem where the two families meet. A path that
started at the empty diagram must continue all the way to the full
rectangle. A path that started one rank later must stop one rank
earlier, and so on.

For positive integers $m,n$ let
\[
 L(m,n)=\{\lambda\in\Z^m:n\ge\lambda_1\ge\cdots\ge\lambda_m\ge0\},
 \qquad N=mn.
\]
We order diagrams by inclusion, or equivalently by coordinatewise
comparison. Write $P_j$ for the set of diagrams of size
$|\lambda|=\sum_i\lambda_i=j$. The map
$\lambda\mapsto\bar\lambda=(n-\lambda_m,\ldots,n-\lambda_1)$
reverses the order and sends $P_j$ to $P_{N-j}$.
A \emph{symmetric chain} is a saturated chain whose endpoint ranks
sum to $N$. A symmetric chain decomposition (SCD) partitions the
vertices into such chains. On a subset, in particular on
\[
 P_{[R,N-R]}=\bigcup_{j=R}^{N-R}P_j,
\]
we continue to require single-cell steps and the same endpoint sum.

\subsection{The endpoint theorem}

The existence of an SCD for every rectangle is the Grassmannian
case of a question of Stanley \cite{west,bdmu}. The rank and Sperner
properties of these lattices fit into Stanley's Lefschetz theory
\cite{stanley}. Explicit decompositions for all widths were given by
Lindstr\"om for three rows \cite{lind}, West for four \cite{west},
and Wen for five and six \cite{wenfive,wen}. We allow any fixed
number of rows.

\begin{theorem}\label{th:main}
For every positive integer $m$ there exists $n_0(m)$ such that
$L(m,n)$ has a symmetric chain decomposition for all $n\ge n_0(m)$.
\end{theorem}

In an SCD of $P_{[R,N-R]}$, every vertex of $P_R$ starts a chain
that reaches $P_{N-R}$. These chains define a bijection between the
two boundary ranks. For a given bijection $\sigma:P_R\to P_{N-R}$,
let $D_m(n;R,\sigma)$ denote the number of SCDs of this interval
inducing $\sigma$. The order in which the chains are listed is immaterial.

\begin{theorem}\label{th:wide}\label{thm:count}
Fix $m\ge3$. There are positive constants $c_m,b_m,B_m$ such that
for all sufficiently large $n$, every integer $0\le R\le c_m n$,
and every bijection $\sigma:P_R\to P_{N-R}$,
\begin{equation}\label{eq:count}
 \exp(b_m n^m)\le D_m(n;R,\sigma)\le \exp(B_m n^m).
\end{equation}
The same bounds hold for the number of SCDs of $L(m,n)$ extending
any two independently chosen systems of injections along covers,
one from rank $0$ up to $R$ and the other from $N$ down to $N-R$.

In either setting there is a decomposition admitting at least
$\gamma_m n^m$ independent changes on pairwise disjoint sets of
vertices, for a constant $\gamma_m>0$ depending only on $m$. Each change replaces six cover
edges by six others. Applying any subset of the changes preserves
the prescribed data and gives a distinct decomposition.
\end{theorem}

Here a system specifies an injection of the entire current rank
into the next at each step. In the second assertion, no boundary
bijection is prescribed in addition to the two systems. Each system
groups its final vertices by the rank at which their paths began,
measured from its own end. The two groups of index $j$ both have
size $|P_j|-|P_{j-1}|$, with $P_{-1}=\varnothing$. Pairing within
corresponding groups therefore gives a boundary bijection compatible
with symmetry. This explains why control of the pairing suffices.

At $R=0$ the boundary bijection is unique. Thus the total number
$D_m(n)$ of decompositions satisfies $\log D_m(n)=\Theta_m(n^m)$
for fixed $m\ge3$. For two rows Dorward proved
$D_2(n)=(\lfloor n/2\rfloor+1)!$ \cite[Theorem~2.1]{dorward}.
It follows that
\[
 \lim_{n\to\infty}\frac{D_m(n)}{A^n}=\infty
 \qquad(m>1\text{ fixed},\ A>0),
\]
as conjectured in \cite[Conjecture~1.2]{dorward}. The separate
conjecture there for partitions into distinct parts concerns a
different lattice.

\subsection{The range of arbitrary pairings}

The order of the range in Theorem~\ref{th:wide} is forced by
comparability. Assume $m\le n$ and $0\le R\le N/2$. Every element
of $P_R$ lies below every element of $P_{N-R}$ precisely when
\begin{equation}\label{eq:depthbound}
 R+\lfloor R/m\rfloor\le n.
\end{equation}
In fact, for $\lambda,\mu\in P_R$ we need
$\lambda_i+\mu_{m+1-i}\le n$ for all $i$. At $i=1$ the two maxima
are $\min(n,R)$ and $\lfloor R/m\rfloor$, attained independently by
filling rows successively and by balancing the parts. This rules
out $R>n$ and gives necessity. Conversely, the sum of reciprocals
below is largest at the ends, so
\[
 \lambda_i+\mu_{m+1-i}
 \le\left\lfloor R\left(\frac1i+\frac1{m+1-i}\right)\right\rfloor
 \le R+\lfloor R/m\rfloor.
\]

In two rows even comparable pairs can be incompatible. Each step
changes the smaller part by zero or one. Disjoint paths on the same
interval preserve the strict order of their smaller parts, since
a rank and a smaller part determine the diagram. Thus for
$2\le R\le n$ some bijections are impossible. The extra direction
available in three rows will allow three paths to exchange their
endpoints cyclically.

\subsection{The two uses of a shadow}

Start with an SCD between ranks $k$ and $N-k$. To extend it by
one rank on each side we must choose the \emph{same} chains at
both ends. Put $a=|P_{k-1}|$, $b=|P_k|$, and write $\sh T$ for
the set of immediate predecessors of $T\subseteq P_k$.
A common mass greater than $(a-1)/b$ sent from each point of $P_k$
to its predecessors, with capacity one at each receiving point,
suffices for every interior pairing. Indeed, the two transports
can be joined across any bijection. A flow of value greater
than $a-1$ then guarantees an integral flow of value $a$. The usual
normalized matching condition would require mass $a/b$.
Already in three rows a single forced edge can prevent this
stronger transport.

For example, take ranks $3$ and $4$ in $L(3,n)$ with $n\ge4$.
The only successor of $(1,1,1)$ is $(2,1,1)$. Removing this
successor from rank $4$ leaves a family $T$ of three diagrams
with just two predecessors, $(3,0,0)$ and $(2,1,0)$. Here
\[
 \frac{a-1}{b}=\frac12
 <\frac{|\sh T|}{|T|}=\frac23
 <\frac34=\frac ab .
\]
Any two rank-$4$ diagrams have at least two distinct predecessors
between them, so the minimum ratio is indeed $2/3$. The total
transport is $8/3$, enough to select three chains by integrality.

The second use of a shadow concerns the pairing itself. Suppose
that all but $u_k$ of the pairs can be changed freely, subject
possibly to parity. When extending, we want to keep as few of
the $u_k$ fixed pairs as possible. For a family $A$ at rank $k-1$,
the excess $|\Gamma A|-|A|$ of its upper shadow measures how many
successors it can afford to forgo. The cut formula of
Section~\ref{sec:extend} combines the excesses from the two ends.
With
\[
 d=m-1,\qquad \beta=(m!\,d!)^{-1/d},
\]
the sharp estimate in Section~\ref{sec:amplify} gives, for
$k\le n$ and $u_{k-1}$ large,
\[
 u_k^{1/d}-u_{k-1}^{1/d}\ge\beta-O_m(u_{k-1}^{-1/d}).
\]
The significance of $\beta$ is that $|P_k|^{1/d}=\beta k+O_m(1)$.
For example, let $H\le n$ and fix $0<\rho<1$. If at most a
fraction $1-\rho$ of the pairs at depth $H$ are fixed, then
$u_H^{1/d}$ is at most
$(1-\rho)^{1/d}\beta H+O_m(1)$. At the indicated rate of decrease
these pairs disappear after at most $(1-\rho)^{1/d}H+O_m(\log H)$
steps. Even a small positive $\rho$ leaves a linear distance to
rank zero.

It remains to find that initial freedom. We separate the band
$\lambda_1-\lambda_m\le w$ from its exterior, taking $w$ coprime
to $m$. Over a long central interval the band has the same size
in every rank. Sections~\ref{sec:orbit} and~\ref{sec:cap} prove
the transport estimate both in the full lattice and after removing
the band. Sections~\ref{sec:plateau} and~\ref{sec:gridroute}
construct perfect matchings within the band. There we can permute
a positive fraction of the paths and, independently, vary their
edges without changing their endpoints. Section~\ref{sec:finish}
chooses $w$ proportional to $n$ and joins the constructions.
All asymptotic constants may depend on the fixed height $m$.

\section{Extending both ends of a chain}\label{sec:extend}

Only the cover relations and the order-reversing bijection will
matter in this section. Let $X,Y$ be consecutive ranks $k-1,k$
of sizes $1\le a\le b$,
and identify the two reflected ranks with copies of $X,Y$ by
complementation. We also use this notation on a complement-invariant
subset, keeping only the edges between its vertices. For $A\subseteq X$
and $T\subseteq Y$, denote the upper and lower shadows by $\Gamma A$
and $\sh T$. Write
\[
 e(A)=|\Gamma A|-|A|,\qquad
 c(X,Y)=\min_{\varnothing\ne T\subseteq Y}\frac{|\sh T|}{|T|}.
\]
The capacitated form of Hall's theorem identifies $c(X,Y)$ with the
largest common mass that each $y\in Y$ can send to its predecessors
with load at most one at each $x\in X$. Indeed, for mass $c$ the
cut inequalities are precisely $c|T|\le|\sh T|$. Taking $T=Y$
gives $c(X,Y)\le a/b$. Equality is called normalized matching.

\subsection{A strict inequality for extension}

We use a small relaxation of the normalized matching condition
in the symmetric chain argument of Griggs \cite{griggs}. It will be
convenient to write the relaxation as
\begin{equation}\label{eq:shadow}
 b|\sh T|>(a-1)|T|\qquad(\varnothing\ne T\subseteq Y).
\end{equation}

\begin{theorem}\label{th:extend}
Suppose $1\le k\le\lfloor N/2\rfloor$ and \eqref{eq:shadow} holds.
Every SCD on ranks $k$ through $N-k$ extends to ranks $k-1$ through
$N-k+1$ by lengthening some chains at both ends. In fact the
two boundary matchings exist for any given bijection between the
two copies of $Y$.
\end{theorem}
\begin{proof}
Denote the bijection by $\pi$. Use a network
\[
 s\longrightarrow X_L\longrightarrow Y_L
 \xrightarrow{\ \pi\ }Y_R\longrightarrow X_R\longrightarrow t.
\]
Give the source arcs, the arcs $y\to\pi(y)$ and the sink arcs
capacity one. The other arcs follow covers on the left and their
reverses on the right, with no capacity constraint. Use the
transport of mass $c(X,Y)$ in reverse on the left and forward on
the right. All middle arcs carry the same mass, so these flows
agree across $\pi$. The value $bc(X,Y)$ exceeds $a-1$ by
\eqref{eq:shadow}. Integrality of maximum flow gives a flow of
value $a$. Its middle arcs select exactly the chains to extend.
\end{proof}

In particular \eqref{eq:shadow} gives a matching saturating $X$
even if only the two ranks are given, by taking a second copy of
their incidence graph. When $a=b$ it gives a perfect matching.
Thus the same condition can start the construction at the central
pair for odd $N$. For even $N$ the middle rank starts as singletons.

\subsection{The number of pairs that must survive}

Fix a partial bijection $\pi:D_L\to D_R$ between subsets of the two
copies of $Y$. Its $u=|D_L|$ pairs are called \emph{fixed}, and the
remaining boundary vertices are \emph{free}. A fixed pair specifies
only the endpoints of a chain. We say that the free vertices can
be paired arbitrarily if every completion of $\pi$ occurs in an SCD
of the interval. We will also allow a parity restriction. Relative
to one reference completion, every even permutation of its free
sources must then be possible.

An extension uses two injections from $X$ into $Y$, one on each
side, whose images correspond under a completion of $\pi$. It
inherits a fixed pair whenever it selects its two endpoints.
The following minimum is taken over all completions, initially
ignoring parity.

\begin{lemma}\label{lem:quota}
Suppose at least one such extension of the boundary matching is
feasible. For $A,B\subseteq X$ set
\[
 U(A,B)=(D_L\cap\Gamma A)\cup\pi^{-1}(D_R\cap\Gamma B).
\]
The least possible number of inherited pairs is
\begin{equation}\label{eq:quota}
 u'=\max_{A,B\subseteq X}\{|U(A,B)|-e(A)-e(B)\}.
\end{equation}
\end{lemma}
\begin{proof}
The expression is a lower bound. At most $e(A)$ neighbors of $A$
can go unused by the left injection, and at most $e(B)$ neighbors
of $B$ by the right one. Every pair in the union that is not
inherited uses at least one of these allowances.

To see that there is no further obstruction, keep the unit middle
arcs for the fixed pairs only. Send each free left vertex to a
common vertex $v_L$ by a unit arc and join $v_R$ to each free right
vertex by a unit arc. For an integer $0\le j\le a$ impose
\[
 f(v_L,v_R)\ge a-j,\qquad f(t,s)=a
\]
on two added arcs, the first of unlimited capacity. All other lower
bounds are zero. A feasible integral circulation uses at most $j$
fixed pairs. The selected free vertices can be paired across the
common arc in any order, and the unselected ones can be paired
separately. Conversely, an extension using at most $j$ fixed
pairs yields such a circulation.

For each set of vertices the upper capacity leaving must be at least
the lower bound entering. These conditions suffice by subtracting
lower bounds and applying integral max-flow min-cut to the resulting
imbalances. Since $j=a$ is feasible, only sets containing $v_R$
and excluding $v_L$ need attention. Let $A$ be the left $X$ vertices
inside such a set and $B$ the right $X$ vertices outside it.
Finiteness forces $\Gamma A$ inside on the left and $\Gamma B$
outside on the right.

The smallest outgoing contribution from the middle of the network is
\[
 |\Gamma A|+|\Gamma B|-|U(A,B)|.
\]
A forced free vertex costs one. A fixed pair costs one if both its
endpoints are forced, and zero otherwise, since the two endpoints
can then be put on the same side. Thus each pair in the union saves
exactly one unit. At the terminals the minimum net contribution is
$(a-|A|)+(a-|B|)-a$, attained with $s$ inside and $t$ outside.
Moving $s$ outside adds $|A|$ and moving $t$ inside adds $|B|$.
After subtracting $a-j$ for the common arc, the minimum slack is
$j+e(A)+e(B)-|U(A,B)|$. This proves \eqref{eq:quota}, since
$A=B=\varnothing$ gives zero.
\end{proof}

\begin{corollary}\label{cor:parity}
Fix optimal injections in Lemma~\ref{lem:quota}. If the free
vertices can be paired arbitrarily on the old interval, the same
holds on the new interval with just the $u'$ inherited pairs fixed.
If the old freedom is subject to parity and there are at least
three old free sources, the new freedom holds at least up to parity.
\end{corollary}
\begin{proof}
The injections separate free vertices into selected and unselected
sets of equal size on the two sides, respectively. A desired pairing
on the new free vertices prescribes exactly the pairing of the
selected old free vertices. Complete it on the unselected ones
and realize the resulting old pairing before extending the chains.

With a parity restriction, two unselected free sources suffice to
adjust the sign. If there are fewer than two, at least two free
sources were selected. Exactly one parity of the selected pairing
then gives the required total sign. Conjugating relative permutations
by the fixed injections preserves their sign.
\end{proof}

Throughout this argument any interior edges common to the allowed
realizations can be retained. No step requires cutting an existing
chain and rejoining its pieces.

\section{Upper shadows and the distance to the boundary}\label{sec:amplify}

We first analyze the steps with $k\le n$. In this range the width
constraint has no effect on either rank. Write $\Pm(r)$ for the
partitions of $r$ into at most $m$ parts, padded with zeros,
$p_m(r)=|\Pm(r)|$, and $\Gamma_m$ for the upper shadow with this
height restriction. Throughout the section put
\[
 m\ge3,\quad d=m-1,\quad p=1-1/d,\quad \beta=(m!\,d!)^{-1/d}.
\]
Counting labelled weak compositions and bounding the number with
two equal entries by $O_m((r+1)^{d-1})$ gives
\begin{equation}\label{eq:unrestricted}
 p_m(r)=(\beta r)^d+O_m((r+1)^{d-1}).
\end{equation}
We need an estimate for the growth of an arbitrary family that
has the same leading coefficient as the growth of a whole rank.

\subsection{Projections and repeated parts}

Adding to the first row is an injection into the shadow. In the
coordinates $x=(\lambda_2,\ldots,\lambda_m)$ this injection is
the identity, since the rank recovers $\lambda_1$. Thus the excess
counts precisely the new tail vectors.

\begin{proposition}\label{prop:smallfixed}
For $A\subseteq\Pm(r)$ put $e=|\Gamma_m A|-|A|$. Let $P_i^*$
count the projections of its tails obtained by deleting $x_i$.
Then
\[
 P_i^*\le(i+1)e+1,\qquad
 |A|^{m-2}\le\prod_{i=1}^{m-1}((i+1)e+1).
\]
If $A$ contains a nonconstant tuple, then $e\ge1$ and
$|A|^{m-2}\le (m+1)!\,e^{m-1}/2$.
\end{proposition}
\begin{proof}
On each line parallel to the $i$th coordinate take the point with
largest $x_i$. For $i\ge2$, if $x_i<x_{i-1}$ we can increase $x_i$
and obtain a new vector, distinct for each line. Otherwise the
equality $x_i=x_{i-1}$ recovers the point even after deleting
$x_{i-1}$. Hence $P_i^*\le e+P_{i-1}^*$.

For $i=1$ increase the first part strictly below the maximum,
unless the tuple is constant. When $\lambda_1>\lambda_2$ this
increases $x_1$ and gives a new vector by maximality. When the
first two parts agree, the image still has a tied maximum and
cannot be a first-row image. If the maximum in the result occurs
$s$ times, its old multiplicity was $s$ or $s-1$. Each possibility
determines the changed row. There is at most one constant tuple,
so $P_1^*\le2e+1$. The discrete Loomis--Whitney inequality
\cite{lw} gives $|A|^{m-2}\le\prod_i P_i^*$.

For positivity take a nonconstant member with smallest first part.
A tied maximum gives a new vector as above. Otherwise increase the
second part. A first-row predecessor of the result would have
smaller first part and second part strictly larger than its third,
contrary to the choice. Finally $(i+1)e+1\le(i+2)e$ for $e\ge1$.
\end{proof}

\subsection{Passing from labelled tuples to partitions}

Let $U$ consist of all coordinate permutations of members of $A$
and let $V$ be the analogous lift of $\Gamma_m A$. Every coordinate
of a labelled tuple can be increased. Sorting after the increment
gives a cover, and permuting the coordinates of one such cover gives
all its labellings. Thus $V=\bigcup_{i=1}^m(U+e_i)$, where $e_i$
denotes a standard basis vector.

A direct estimate of the number of tuples with repeated coordinates
would cost as much as the main term in the shadow. The following
comparison instead counts the change in the stabilizers across a
single step. Write $\delta_A=1$ if $A$ contains a constant tuple and
$\delta_A=0$ otherwise.

\begin{lemma}\label{lem:orbitcomparison}
For every $A\subseteq\Pm(r)$,
\begin{equation}\label{eq:orbitcomparison}
 m!\bigl(|\Gamma_m A|-|A|\bigr)
 \ge |V|-|U|-(m-1)\delta_A .
\end{equation}
Equality holds for a singleton constant tuple.
\end{lemma}
\begin{proof}
For $\tau\in S_m$ let $F_\tau$ be its set of fixed indices,
$f_\tau=|F_\tau|$, and use superscripts for fixed sets of tuples.
For $y\in U$ let $C(y)=\{i:y_i=y_1\}$. We claim
\begin{equation}\label{eq:stabcost}
 |V^\tau|-|U^\tau|\ge
 (f_\tau-1)\,\bigl|\{y\in U^\tau:F_\tau\subseteq C(y)\}\bigr|.
\end{equation}
For $f_\tau=0$ the right side is $-|U^\tau|$. For $f_\tau\ge1$
freeze the entries outside $F_\tau$. On every nonempty slice of
$U^\tau$ we can increase any of the $f_\tau$ remaining entries.
This gives at least $f_\tau-1$ more points than the size of the
slice. Indeed, translate the slice by the lexicographically least
available unit vector and translate its greatest point also by
each of the other unit vectors. These additional points lie beyond
the first translate. At most one tuple on the slice has all the
remaining entries equal, since their sum is fixed. Distinct slices
have disjoint images, proving \eqref{eq:stabcost}.

Sum the right side first for a given $y$. A permutation stabilizing
$y$ permutes each block of equal entries separately. The condition
$F_\tau\subseteq C(y)$ allows an arbitrary permutation on $C(y)$
and requires a derangement on every other block. For any fixed
choices of these derangements the sum of $f_\tau-1$ is zero,
since the average number of fixed points of a permutation of the
nonempty set $C(y)$ is one. The sum is also zero if there are no
such choices. Omitting the identity removes a contribution only
when $C(y)$ is the entire index set, and that contribution is $m-1$.
Thus the sum of the left sides over $\tau\ne1$ is at least
$-(m-1)\delta_A$. Adding the identity term and applying Burnside's
formula proves \eqref{eq:orbitcomparison}. For a constant singleton
the two lifts have sizes $1$ and $m$ and the two orbit counts agree.
\end{proof}

\begin{theorem}\label{th:sharp}
Uniformly over $r$ and $A\subseteq\Pm(r)$ of size $L\ge1$,
\[
 |\Gamma_m A|-L\ge d\beta L^p-O_m(L^{1-2/d}).
\]
The leading coefficient is optimal. For $m=3$ the bounded error
cannot be replaced by $o(1)$.
\end{theorem}
\begin{proof}
We first establish the inequality for a simplex in the integer
lattice. If $B\subset\Z^d$ is finite and nonempty and
$\Vset_d=\{0,e_1,\ldots,e_d\}$, then
\begin{equation}\label{eq:sharpordinary}
 |B+\Vset_d|-|B|\ge c_d |B|^{1-1/d},
 \qquad c_d=d/(d!)^{1/d}.
\end{equation}
In dimension one the largest point gives an extra image. In higher
dimensions let $b_i$ be the size of the slice at last coordinate
$i$ and $a_i$ its increase in size in $B+\Vset_d$. Write
$E=\sum_i a_i$ and $T_i=\sum_{j>i}a_j$. The vertical move gives
$a_i\ge b_{i-1}-b_i$, hence $T_i\ge b_i$ by telescoping. The
horizontal moves give $a_i\ge c_{d-1}b_i^{1-1/(d-1)}$ whenever
$b_i>0$. Therefore
\[
 |B|\le\frac{1}{c_{d-1}}\sum_i a_i T_i^{1/(d-1)}
 \le \frac1{c_{d-1}}\int_0^E t^{1/(d-1)}\,dt
 =\frac{d-1}{d c_{d-1}}E^{d/(d-1)}.
\]
Here $T_i+a_i=T_{i-1}$, so the sum uses the left endpoints of
the intervals of integration. This gives \eqref{eq:sharpordinary}.

Delete the first coordinate in each of the two labelled ranks.
The projections are injective and the second projected set is the
first plus $\Vset_d$. By Lemma~\ref{lem:orbitcomparison},
\[
 m!e\ge c_d|U|^p-d\delta_A,\qquad e=|\Gamma_m A|-L.
\]
We can assume $e\le d\beta L^p$. Each equality between two parts
determines one tail coordinate from the others, also when one
of the parts is the first. Proposition~\ref{prop:smallfixed} thus
bounds the number of members with a tie by $O_m(e+1)$.
Consequently $|U|=m!L+O_m(L^p)$, and
\[
 e\ge \frac{c_d}{m!}(m!L)^p-O_m(L^{2p-1})
     =d\beta L^p-O_m(L^{1-2/d}).
\]

For sharpness take $A=\Pm(r)$, whose shadow is the whole next
rank. Conjugating partitions and cancelling the factor for parts
of size one gives
\[
 \sum_{r\ge0}\bigl(p_m(r+1)-p_m(r)\bigr)z^{r+1}
 =\prod_{i=2}^m(1-z^i)^{-1}-1.
\]
The pole at $1$ has order $d$ and leading factor $1/m!$. Every other pole has order at most
$\lfloor m/2\rfloor\le d-1$. Partial fractions give
\begin{equation}\label{eq:rankdiff}
 p_m(r+1)-p_m(r)=d\beta^d r^{d-1}+O_m((r+1)^{d-2}),
\end{equation}
which together with \eqref{eq:unrestricted} gives the stated
coefficient. In three rows, summing
$1+\lfloor(r-3j)/2\rfloor$ over $0\le j\le\lfloor r/3\rfloor$
gives $p_3(6s)=3s^2+3s+1$ and $p_3(6s+1)-p_3(6s)=s$.
The leading term of the bound is then $s+1/2+o(1)$.
\end{proof}

\subsection{The disappearance of fixed pairs}

For the moment assume \eqref{eq:shadow} on the full ranks for
$k_*\le k\le H\le n$, where $k_*$ depends only on $m$. We prove
this hypothesis in Theorem~\ref{th:exterior}. Starting at depth
$H$, take an optimum in Lemma~\ref{lem:quota} at each outward step
and retain as fixed precisely the pairs inherited from the preceding
step. Write $u_k$ for their number at depth $k$. This numerical
procedure can be run without a parity constraint, since
Theorem~\ref{th:extend} guarantees feasibility for any completion.

\begin{proposition}\label{prop:sharpamp}
If $u_R>0$ and $k_*\le R\le H$, then
\begin{equation}\label{eq:distance}
 H-R\le \beta^{-1}u_H^{1/d}+O_m(\log(2+u_H)).
\end{equation}
Suppose a proportion at least $\rho$ of the endpoints at depth $H$
are free up to parity, where $0<\rho<1$ is fixed. For all sufficiently
large $H$, every boundary bijection is realizable at each integer depth
\begin{equation}\label{eq:freerange}
 0\le R\le \bigl(1-(1-\rho)^{1/d}\bigr)H-C_m\log H
\end{equation}
for a sufficiently large constant $C_m$. Interior edges common to
the initial realizations may be kept fixed.
\end{proposition}
\begin{proof}
Take maximizing sets $A,B$ in \eqref{eq:quota} for the step from
$k$ to $k-1$. Bounding the union first by $u_k$ and then by the
sum of the two shadow sizes gives
\[
 u_k-u_{k-1}\ge e(A)+e(B),\qquad u_{k-1}\le |A|+|B|.
\]
In particular the counts cannot increase on the way out. Put
$z=u_{k-1}$ and $t=|A|+|B|$. The two leading powers in
Theorem~\ref{th:sharp} sum to at least $t^p$. The errors sum to
$O_m(t^{1-2/d})$, counting no error for an empty family. The
resulting lower bound is increasing for large $t$. Thus for large $z$
\[
 u_k\ge z+d\beta z^p-O_m(z^{1-2/d}).
\]
Taking the $d$th root of this lower bound gives
\begin{equation}\label{eq:rootincrement}
 u_k^{1/d}-u_{k-1}^{1/d}\ge\beta-O_m(z^{-1/d}).
\end{equation}

If $z>0$ and $m\nmid k-1$, at least one maximizing family is
nonempty and neither can contain a constant tuple. Hence $u_k>z$
by Proposition~\ref{prop:smallfixed}. Starting at $u_R>0$ and
reading the inequalities inward, only $O_m(1)$ steps are needed
to reach the range where the root increment is at least $\beta/2$,
unless we reach $H$ first. In particular
$u_j\gg_m(1+j-R)^d$ for $R\le j\le H$. Summing
\eqref{eq:rootincrement} now costs at most a harmonic sum,
\[
 u_H^{1/d}\ge\beta(H-R)-O_m(1+\log(1+H-R)).
\]
The preliminary bound $H-R\ll_m u_H^{1/d}$ proves \eqref{eq:distance}.

Let $R_0$ be one more than the floor of the upper bound in
\eqref{eq:freerange}. Since $u_H\le(1-\rho)p_m(H)$,
\eqref{eq:unrestricted} and \eqref{eq:distance} force $u_{R_0}=0$
for large enough $C_m$. To justify the parity condition down to
this rank we need a lower bound on the number of free vertices at
\emph{every} step. Write $a=p_m(k-1)$, $b=p_m(k)$. Applying
\eqref{eq:shadow} to $Y\setminus\Gamma A$ and using
$|\sh(Y\setminus\Gamma A)|\le a-|A|$ gives
\[
 e(A)\ge (1-a/b)|\Gamma A|-1.
\]
This also holds for $\Gamma A=Y$. Applying it to both maximizing
sets and using $|U(A,B)|\le|\Gamma A|+|\Gamma B|$ gives
\[
 u_{k-1}\le (a/b)u_k+2,\qquad
 \frac{u_{k-1}}a\le\frac{u_k}b+\frac2a .
\]
Since $R_0\asymp_{m,\rho} H$, the accumulated increase in the
fixed fraction is $O_{m,\rho}(H^{1-d})=o(1)$. Thus at least a
fraction $\rho/2$ remains free, and Corollary~\ref{cor:parity}
applies throughout.

At $R_0$ an entire parity class of bijections is available.
Use the first-row injections on both sides for the next step,
pairing their images as requested at $R_0-1$. By \eqref{eq:rankdiff}
at least two vertices on each side remain unselected and can be
used to adjust the sign. Every smaller rank follows by the same
injections, now with no restriction on the sign.
\end{proof}

The coefficient in \eqref{eq:distance} is sharp for the rule of
retaining every inherited pair. At depth $H$ fix the sources
$\Pm(H-mt)+t\one$ for an integer $t$ with $k_*\le mt\le H$, where
$\one=(1,\ldots,1)$. Every successor of a tuple with all entries
at least $t$ still has that property. Hence at least one pair
remains fixed at depth $mt$, whatever injections are used, and the
initial count is $p_m(H-mt)$. This example concerns the extension
rule alone. It places no upper bound on other ways of changing
the chains.

\section{Transport in a rectangle with a band removed}\label{sec:orbit}

To obtain the freedom required by Proposition~\ref{prop:sharpamp},
we reserve diagrams of small spread \mbox{$\spr(\lambda)=\lambda_1-\lambda_m$}.
We first decompose the remaining diagrams and verify the transport
hypothesis of the proposition.

\subsection{The two regions}

Fix $m\ge3$. For a positive integer $w$ coprime to $m$, the
\emph{band} consists of diagrams with spread at most $w$.
Let $Q_r$ be the weakly decreasing \emph{integer} tuples of sum $r$
with this spread bound, allowing entries outside $[0,n]$. A band
layer is \emph{full} if it contains all of $Q_r$. In particular it
is full when $w\le r/m\le n-w$, since every entry lies within $w$
of the mean.

\begin{lemma}\label{lem:residues}
Reduction modulo $w$ identifies $Q_r$ with the multisets of $m$
residues of sum $r\bmod w$. A cover between successive layers
increments one residue cyclically. In particular
\begin{equation}\label{eq:q}
 |Q_r|=q=\frac1w\binom{w+m-1}{m}\asymp_m w^{m-1}.
\end{equation}
\end{lemma}
\begin{proof}
Represent the residues in $[0,w-1]$ and let $s$ be their sum.
Write $(r-s)/w=mh+j$, $0\le j<m$. Add $hw$ to every entry
and a further $w$ to the $j$ smallest, then sort. The spread bound
allows the multiples added to differ by at most one, and an entry
receiving the larger multiple must start no larger than any entry
receiving the smaller. This proves uniqueness even in the presence
of ties.

To increment a residue, increase the first row of the corresponding
length. If the extremes differ by $w$ and represent that same
residue, use the shorter length. This is exactly the choice needed
to preserve the spread bound. Finally, translating all residues by
$a$ adds $ma$ to the sum modulo $w$. Coprimality makes all sum
classes equinumerous, proving \eqref{eq:q}.
\end{proof}

Write $P_j^{(w)}$ for the exterior $\{\lambda\in P_j:\spr(\lambda)>w\}$.
We also allow $w=0$ as a convention for \emph{no deletion}, so
$P_j^{(0)}=P_j$ and $q=0$ in that case. Let $X=P_{k-1}^{(w)}$
and $Y=P_k^{(w)}$, of sizes $a,b$ respectively.
Shadows between these ranks use only the retained vertices.
We use $a_0,b_0$ for the original rank sizes and $\sh_0$ for
the original lower shadow.

\begin{theorem}\label{th:exterior}\label{th:eventual}
For each $m\ge3$ there is a constant $C_m$ such that, for all
allowed $w$ and all
\begin{equation}\label{eq:high}
 C_m(w+1)\le k\le\lceil mn/2\rceil,
\end{equation}
we have $1\le a\le b$ and $b|\sh T|>(a-1)|T|$ for every nonempty
$T\subseteq Y$. If $H\ge C_m(w+1)$ is an integer with $2H\le N$,
the retained vertices on $[H,N-H]$ have an SCD.

For $m\ge4$ let $D$ be the vertices of $X$ with just one successor
in $Y$, and $M=|D|$. If $b>a$, the families violating normalized
matching are precisely
\begin{equation}\label{eq:exceptions}
 T=Y\setminus\Gamma S,\qquad \varnothing\ne S\subseteq D.
\end{equation}
If $a=b$ there are no violations. In both cases
\begin{align}
 \max_{T\subseteq Y}\bigl((a/b)|T|-|\sh T|\bigr)
    &=(1-a/b)M,\label{eq:maxdef}\\
 c(X,Y)&=\frac{a-M}{b-M}.\label{eq:bestload}
\end{align}
\end{theorem}

The scale of the deletion is important. The two ranks lose the
same $q$ points when both band layers are full, but $q$ can be much
larger than the difference of successive rank sizes. For a family
in the exterior, only predecessors of spread exactly $w$ can be
lost. Their number on one rank is $O_m((w+1)^{m-2})$, since the
middle $m-2$ parts relative to the minimum and the sum determine
the tuple. This smaller loss can be absorbed for families of
intermediate density. Section~\ref{sec:cap} handles the two ends
of the density range and completes the proof.

\subsection{Rank matchings and a quantitative shadow bound}

We record the rank matching used below. Identify $\lambda$ with
the occupied sites $i_j=\lambda_{m+1-j}+j-1$ for $1\le j\le m$
in $\{0,\ldots,L-1\}$, where $L=m+n$. Its rank is
$\sum_j i_j-\binom m2$. On an orthonormal basis define
\[
 Ue_i=\sqrt{(i+1)(L-1-i)}\,e_{i+1}\quad(i<L-1),
 \qquad Ue_{L-1}=0,\qquad D=U^* .
\]
Extend both operators by the derivation rule to the $m$th exterior
power. An attempted move to an occupied site vanishes and every
other nonzero move of $U$ is a cover with positive coefficient.
The diagonal entries $L-1-2i_j$ of the single-site commutator
add to $N-2k$ on rank $k$. Thus for a vector $v$ on this rank,
\[
 \|Uv\|^2=\|Dv\|^2+(N-2k)\|v\|^2 .
\]
Below the middle $U$ is injective. A nonzero term in a maximal
minor of full column rank gives a matching saturating the lower
rank. Reflection gives downward matchings above the middle, and
the odd central pair has a perfect matching. This argument applies
in every smaller rectangle as well.

\begin{theorem}\label{thm:orbit}
For $1\le k\le\lceil mn/2\rceil$ and $T\subseteq P_k$ one has
\begin{equation}\label{eq:bulk}
 |\sh_0 T|-\frac{a_0}{b_0}|T|
 \ge \frac{c}{k}\min\{|T|,b_0-|T|\}-C k^{m-3},
\end{equation}
where $c,C>0$ depend only on $m$. In particular $b_0\asymp_m k^{m-1}$
and any violation of normalized matching in the full ranks has
$\min(|T|,b_0-|T|)=O_m(k^{m-2})$.
\end{theorem}

Replacing $n$ by $\min(n,k)$ leaves both ranks unchanged, so for
the proof we take $n\le k\le\lceil mn/2\rceil$. First distinguish
the coordinates. Set
\[
 \Omega_r(t)=\{y\in\{0,\ldots,n\}^r:\textstyle\sum_i y_i=t\},
 \qquad H_r(t)=|\Omega_r(t)|,
\]
with counts zero off the support. We need a transport which gives
positive weight even to steps near the ends of a coordinate interval.

\begin{lemma}\label{lem:couple}
For $1\le t\le rn$ the uniform measures on $\Omega_r(t)$ and
$\Omega_r(t-1)$ admit a coupling that lowers one coordinate by one.
When $r=m\ge3$ and $n\le t=k\le\lceil mn/2\rceil$, for all large
$n$ the conditional probability $p_i(y)$ of lowering coordinate $i$
at $y$ can be made to satisfy, simultaneously for all $i,y$,
\begin{equation}\label{eq:weights}
 p_i(y)\ge c'_m\,y_i(n-y_i+1)/n^2
\end{equation}
for some $c'_m>0$.
\end{lemma}

\begin{proof}
The sequences $H_r$ are log-concave with interval support. Indeed
the Toeplitz matrix of an interval indicator has nonnegative
two-by-two minors, and convolution preserves this property by
Cauchy--Binet. Induct on $r$, starting with the unique coupling
for $r=1$. Write $A=H_r(t-1)$, $B=H_r(t)$ and $H=H_{r-1}$.
The first coordinates $J,I$ on the upper and lower levels have
masses $H(t-j)/B$ and $H(t-1-j)/A$ at $j$. Subtracting cross
products of their marginal probabilities gives
\begin{align}
 AB\bigl(\Pr(I<j)-\Pr(J<j)\bigr)
 &=\sum_{0\le u<j\le v\le n}
 \bigl[H(t-1-u)H(t-v)\notag\\
 &\hspace{35mm}{}-H(t-u)H(t-1-v)\bigr]\ge0 .
 \label{eq:couple}
\end{align}
Each summand is nonnegative by log-concavity. Also $I+1$
stochastically dominates $J$, since their masses are proportional
to the same sequence $H(t-j)$ on $[1,n+1]$ and $[0,n]$ respectively.
Using the same quantile gives $I\le J\le I+1$. When $J=I+1$ keep
the remaining coordinates identical and uniform at the common
total. When $J=I$ use the inductive coupling. In either case the
upper tail is uniform given the first-coordinate pair. Thus at any
upper tuple with $y_1=j\ge1$ the probability of reducing this
coordinate is
\[
 q_j=\frac{\Pr(I<j)-\Pr(J<j)}{\Pr(J=j)}.
\]

For the quantitative assertion we use the density of a sum of $r$
independent uniform variables on $[0,1]$. For $r\ge2$, inclusion
and exclusion in the count of weak compositions gives
\begin{equation}\label{eq:density}
 n^{1-r}H_r(s)=h_r(s/n)+O_r(n^{-1}),\qquad
 h_r(x)=\frac{1}{(r-1)!}\sum_{i=0}^r(-1)^i\binom ri(x-i)_+^{r-1}
\end{equation}
uniformly on the support, with $h_r$ zero outside $[0,r]$.
The density is positive and strictly log-concave on $(0,r)$.
Indeed $h_r^{1/(r-1)}$ is concave by Brunn--Minkowski on parallel
sections of the cube. The triangular density for $r=2$, followed
by symmetry and $h'_r(x)=h_{r-1}(x)-h_{r-1}(x-1)$ for $r\ge3$,
gives strict increase to the midpoint and strict decrease thereafter.
For unequal density values strict log-concavity now follows from
the strict arithmetic-geometric mean inequality. For equal values
the interior of the interval has strictly larger density.

Set $r=m$, $t=k$, $\alpha=k/n$. We have $A,B\asymp_m n^{m-1}$
and $B/A=1+O_m(n^{-1})$ by \eqref{eq:density}. To bound
\eqref{eq:couple} from below, keep only the terms with
\[
 0\le u\le\min(j-1,\lfloor n/8\rfloor),\qquad
 v=j+l,\qquad
 \lfloor(n-j)/2\rfloor\le l\le\lfloor3(n-j)/4\rfloor .
\]
There are $\gg j(n-j+1)$ terms. We may use
$1\le\alpha\le m/2+1/8$ for $n\ge4$. Then
$(k-u)/n\in[\alpha-1/8,\alpha]$ and
$(k-v)/n\le\alpha-1/2+1/n$. In particular
$H(k-u)\gg_m n^{m-2}$. Also $H(k-v)\gg_m H(k-j)$, since
$(k-j)/4\le k-v\le k-j$. For $k-j\le n$ this follows from
$H(s)=\binom{s+m-2}{m-2}$ in that range. Otherwise use
\eqref{eq:density} on the compact interval $[1/4,m/2+1/8]$
inside $(0,m-1)$.

It remains to quantify the difference between the two ratios
$R(s)=H(s-1)/H(s)$. Interpolate $\log(n^{2-m}H(s))$ linearly
at $s/n$. The interpolants are concave and converge uniformly
on interior compact intervals to $\log h_{m-1}$. Consider the
secant intervals
\[
 [\alpha-3/8,\alpha-5/16],\qquad
 [\alpha-1/4,\alpha-3/16].
\]
The first limiting slope exceeds the second by a uniformly positive
amount, by strict log-concavity and compactness in $\alpha$. For
large $n$ both intervals lie between the grid segments ending at
$(k-v)/n$ and $(k-u)/n$. The left grid slope at $s/n$ is
$-n\log R(s)$. Concavity therefore gives
$R(k-v)\le e^{-c/n}R(k-u)$ for some $c>0$, also true at $k-v=0$
where $R(0)=0$. Since $R(k-u)\ge1/2$ for large $n$, each retained
summand is
\[
 H(k-u)H(k-v)\bigl(R(k-u)-R(k-v)\bigr)
 \gg_m n^{m-3}H(k-j).
\]
Dividing their sum by $A H(k-j)$ gives the desired bound on $q_j$.
Average the couplings over the $m$ choices of first coordinate.
Each coordinate retains at least $1/m$ of its own bound.
\end{proof}

\subsection{The surplus across a cut}

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
Lift $T$ to its full inverse image $U$ under sorting in
$\Omega_m(k)$ and $\sh_0 T$ to $V$ in $\Omega_m(k-1)$. The latter
is exactly the set of predecessors of $U$. Write $A=H_m(k-1)$,
$B=H_m(k)$ and $r=A/B$. Under Lemma~\ref{lem:couple} every upper
vertex sends mass $r$ and every lower vertex receives one. The
surplus at $V$ is exactly the mass arriving from outside $U$,
\begin{equation}\label{eq:crossing}
 |V|-r|U|
 =r\sum_{x\in V}\ \sum_{j:\ x+e_j\in\Omega_m(k)\setminus U}
 p_j(x+e_j).
\end{equation}

For each $y\in U$, $z\in\Omega_m(k)\setminus U$, transfer units
from coordinates with $y_i>z_i$ to those with $y_j<z_j$ until $y$
becomes $z$. Process both lists in increasing order, advancing a
list as soon as its current coordinate reaches its final value.
Charge the first step $u\to u-e_i+e_j$ leaving $U$ to $(x,j)$
in \eqref{eq:crossing}, where $x=u-e_i$.

For a fixed step, every coordinate other than $i,j$ is still at its
initial value or already at its final value. Record which, and the
other endpoint value, for each of these $m-2$ coordinates. Since
$y_j\le u_j<z_j$, there are at most $(u_j+1)(n-u_j)$ choices for
the two receiver values. Both donor values are then determined by
the sums. Thus at most
\[
 2^{m-2}(n+1)^{m-2}(u_j+1)(n-u_j)
\]
pairs use this step. There are at most $m-1$ possible donors for
$(x,j)$, and its weight is $\gg_m(u_j+1)(n-u_j)/n^2$ by
\eqref{eq:weights} and $r\asymp_m1$. Summing yields
\[
 |U|(B-|U|)\ll_m n^m (|V|-r|U|),\qquad
 |V|-r|U|\gg_m \frac{\min(|U|,B-|U|)}n .
\]

To pass to unlabelled vertices by Burnside's formula, we need
$|V^\tau|-r|U^\tau|\ge-O_m(n^{m-3})$ for each $\tau\ne1$.
A permutation with at most $m-2$ cycles fixes at most
$(n+1)^{m-3}$ tuples on either layer, since all but one cycle value
determine the last. This leaves transpositions, for which the same
count would be too large by a factor of $n$.

Freeze the common value $s$ of the transposed entries and set
$t=k-2s$, $f=m-2$. The remaining coordinates lie in $\Omega_f(t)$.
If the upper slice of $U^\tau$ has size $u>0$, moving only in
these coordinates gives at least $uH_f(t-1)/H_f(t)$ predecessors,
by Lemma~\ref{lem:couple}, with zero allowed for $t=0$. Since
$r\le1$ by symmetry and log-concavity, the loss on this slice is at
most $(H_f(t)-H_f(t-1))_+$. The sum over $s$ is at most the total
positive variation of the unimodal sequence $H_f$, namely
$\max H_f\le(n+1)^{m-3}$. For the two complete ranks the absolute
difference of transposition counts is bounded by $2\max H_f$ in the
same way. Weighting by $r$ costs $O_m(n^{m-3})$ more because
$1-r=O_m(1/n)$.

Burnside's formula now gives $|a_0-rb_0|=O_m(n^{m-3})$ and
\[
 |\sh_0 T|-r|T|\ge \frac{|V|-r|U|}{m!}-O_m(n^{m-3}).
\]
Use $|U|\ge |T|$, $B-|U|\ge b_0-|T|$, $B/m!\le b_0\le B$
and $n\asymp_m k$. Increasing $C$ covers the bounded values of $n$.
\end{proof}

\subsection{The change in rank size}

We will apply these estimates along sequences for which
$k/(w+1)\to\infty$. After clipping the width at $k$ and passing
to a subsequence, we have $k/n\to x\in[1,m/2]$ and $w=o(n)$.
Both band layers are full if $w>0$. Hence $a=a_0-q$, $b=b_0-q$
are positive for large $n$, with $a\le b$ and $a/b\le a_0/b_0$.
For $m\ge3$ put $g_m=h'_m/h_m$ on $(0,m)$. Then
\begin{equation}\label{eq:caprank}
 a,b\sim \frac{h_m(x)}{m!}n^{m-1},\qquad
 \frac{b-a}a=\frac{g_m(x)+o(1)}n,\qquad
 \frac{b-a}b=\frac{g_m(x)+o(1)}n .
\end{equation}
In fact, before any deletion the same asymptotics hold at every
limiting ratio $0<x<m$ without clipping. The nonidentity terms in
the unweighted rank difference cost $O_m(n^{m-3})$, by the
variation bound just proved. The identity term before division by
$m!$ is $H_{m-1}(k)-H_{m-1}(k-n-1)$, by differencing the last
convolution. Apply \eqref{eq:density} and the derivative formula
for $h_m$. Subtracting the same $q=o(n^{m-1})$ from both ranks
preserves these estimates in the range under consideration.

For $m\ge4$, strict log-concavity makes $g_{m-1}$ strictly
decreasing. Differentiating the convolution gives
\[
 g_m(x)=
 \frac{\int_{x-1}^x g_{m-1}(v)h_{m-1}(v)\,dv}
      {\int_{x-1}^x h_{m-1}(v)\,dv}.
\]
At $v=0$ the product is interpreted by $h'_{m-1}$. Thus for
$1\le x\le m/2$ we have the two strict comparisons
\begin{equation}\label{eq:capgap}
 g_{m-1}(x)<g_m(x),\qquad
 g_m(x)<g_{m-1}(x-1)\quad\text{if }x>1.
\end{equation}
The two ends of this averaging interval correspond to the two faces
of the rectangle that will occur in the induction.

\section{Sparse families and the exceptional cuts}\label{sec:cap}

We prove Theorem~\ref{th:exterior} by induction on $m$, treating
the full ranks and the exterior together. It suffices to work along
arbitrary sequences with $k/(w+1)\to\infty$. Otherwise failures at
arbitrarily large ratios would give a counterexample sequence.
We keep the notation and limiting ratio $x$ of \eqref{eq:caprank}.
A family is called sparse along a sequence if its fraction of the
rank tends to zero.

For $T\subseteq Y$ the loss from $\sh_0 T$ is $O_m((w+1)^{m-2})$,
which is $o(n^{m-2})$. Since $a/b\le a_0/b_0$, \eqref{eq:bulk}
rules out any violation of normalized matching when both $T$ and
$Y\setminus T$ have positive limiting density. After passing to
subsequences we need only treat two cases,
\[
 |T|=o(b),\qquad\text{or}\qquad b-|T|=o(b).
\]
In the second case put $A=X\setminus\sh T$. The original rank
matching gives $|A|\le b_0-|T|=o(a)$, and $\Gamma A$ misses $T$.
Thus a sparse family on the lower rank controls this case.

\subsection{A cutoff near each face}

To expand upward we slice at a given largest part. To expand
downward we slice at a given smallest part. Far enough from these
faces we can use unrestricted increments, provided they remain in
the exterior. We first verify the estimate needed there.

\begin{lemma}\label{lem:extproj}
Let $W\ge2$ be an integer. Suppose $A$ is a nonempty family in $\Pm(r)$ with
spread at least $W$ and let $\Gamma_W$ retain only the successors
of spread at least $W$. Then
\[
 |\Gamma_W A|-|A|\ge c|A|^{(m-2)/(m-1)}
\]
with $c>0$ depending only on $m$, unless $A$ consists of one tuple
$(v^{m-1},v-W)$. Exponents on parts indicate multiplicity.
\end{lemma}
\begin{proof}
Write $e=|\Gamma_W A|-|A|$. Increasing the first part is always
possible. In the first projection of Proposition~\ref{prop:smallfixed}
the increment of the first shorter row can fail only at the last
row and only at spread $W$. This gives just the exceptional tuple,
so $P_1^*\le2e+1$. The inequalities $P_i^*\le e+P_{i-1}^*$ persist
for $2\le i<m-1$. In the last projection an additional obstruction
occurs for maximal points of spread $W$. Each such point is recovered
after deleting $\lambda_2$, since $\lambda_m$ gives
$\lambda_1=\lambda_m+W$ and the sum then gives $\lambda_2$. Thus
$P_{m-1}^*\le e+P_{m-2}^*+P_1^*$.

If $e=0$, every image must be a first-row image. A member with
minimal first part $v$ can have no other move, since its image
would need a predecessor with smaller first part. Hence it is the
exceptional tuple. If there is another member, choose one with
smallest first part greater than $v$. It has a legal non-first
move, whose image must be $(v+1,v^{m-2},v-W)$ by minimality.
Undo this move. If the second part is still $v$, increasing it
gives a tied maximum, impossible for a first-row image. Otherwise
$m=3$ and the member is $(v+1,v-1,v-W)$. Its third part can be
increased since $W\ge2$. The result has spread $W$, so its putative
first-row predecessor has spread $W-1$. This again contradicts
$e=0$. For $e\ge1$ all the projection bounds are $O_m(e)$, and
Loomis--Whitney proves the estimate.
\end{proof}

Index the slices of a family of size $L$ by $s=\lambda_m$ when
taking predecessors and by $s=n-\lambda_1$ when taking successors.
Denote the slices by $A_s$ and the tail by $R_s=\bigcup_{i>s}A_i$.
A move preserving $s$ will be called horizontal. At most one move
per tuple decreases $s$, and it decreases it by one.

On $R_s$ the upward width constraint is inactive in the successor
case, and complementation gives the same fact in the predecessor
case. By Proposition~\ref{prop:smallfixed} or
Lemma~\ref{lem:extproj} with $W=w+1$, a tail of size $D\ge2$ has
at least $D+cD^p$ neighbors, where $p=(m-2)/(m-1)$ and $0<c\le1$
depends only on $m$. Even a singleton has a neighbor. Take the
first $S\ge0$ such that
\begin{equation}\label{eq:capcut}
 |A_{S+1}|\le(c/2)|R_S|^p.
\end{equation}
At every failure, concavity gives
\[
 |R_s|^{1-p}-|R_{s+1}|^{1-p}
 \ge (1-p)|R_s|^{-p}|A_{s+1}|>(1-p)c/2.
\]
It follows that $S=O_m(L^{1/(m-1)}+1)$, which is $o(n)$ for a
sparse family. Count any distinct images of the shallow slices
$0\le s\le S$ first. All these images have index at most $S$.
The tail shadow can overlap them only by a move from $S+1$ to $S$.
Consequently the tail of size $D=|R_S|$ adds at least
\begin{equation}\label{eq:tail}
 D+(c/2)D^p\,\one_{\{D\ge2\}}
\end{equation}
new images. For $D\le1$ the cutoff forces $A_{S+1}=\varnothing$.

Every shallow slice and its immediate neighbors have spread of
order $n$. Indeed in the first slicing the largest part is at
least $k/m$, and in the second the smallest is at most $(k-1)/m$.
Thus deletion of the band affects none of the shallow calculations.
The same cutoff applies in smaller rectangles with the corresponding
dimension and width.

\subsection{Three rows}

\begin{lemma}\label{lem:strict3}
For $m=3$ the strict inequality \eqref{eq:shadow} holds throughout
\eqref{eq:high} for sufficiently large $C_3$.
\end{lemma}
\begin{proof}
Write $\ell=1-a/b$. By \eqref{eq:caprank} and \eqref{eq:density},
\[
 \ell=(g_3(x)+o(1))/n,\qquad
 g_3(1+t)=\frac{2-4t}{1+2t-2t^2}\quad(0\le t\le1/2).
\]

\paragraph{A sparse upper family.}
Slice $T$ by its smallest part $s$. Deleting this part and subtracting
$s$ from the other two gives a two-row rank $u=k-3s$ of width
$n-s$. The horizontal predecessors are exactly its two-row
predecessors. Above its middle the downward matching prevents
any loss. This treats all shallow slices if $x>1$.

Suppose $x=1$ and $u\le n-s$. Index the rank by the smaller part
$0,\ldots,\lfloor u/2\rfloor$. For odd $u$ decreasing the larger part
gives an injection. For even $u$ the preceding rank consists of
the edges of the path on these indices, with incidence given by
the predecessor relation. Every proper subset sees at least as
many edges as vertices. A loss of one occurs only for the whole
even rank, of size $l_s=u/2+1\sim n/2$, where $l_i$ denotes the
size of slice $i$.

Pair each losing slice $s>0$ with $s-1$. The pairs are disjoint
because the parity of $u$ alternates. Decreasing the last part at
$s$ gives $l_s$ distinct targets at $s-1$, where the horizontal
moves already give at least $l_{s-1}$. If $l_{s-1}<l_s$ the union
recovers the lost point. Otherwise
$\ell(l_{s-1}+l_s)\ge2\ell l_s=2+o(1)>1$, so the combined shadow
has size at least $(a/b)(l_{s-1}+l_s)$.

A loss at $s=0$ requires $k$ to be even and the clipped width to
equal $k$. Here
$l_0=k/2+1$ and we need $(b-a+1)l_0>b$. For the full ranks a
second part $j$ permits $1+\min(j,k-2j)$ choices of the third
part for $0\le j\le k/2$. Put $C=\lceil k/3\rceil$ and
$K=k/2-C+1$. Summing and comparing with rank $k-1$ gives
$b_0=C(C+1)/2+K^2$ and $b_0-a_0=K$, since the increase is one
exactly for $C\le j\le k/2$. As $C\le2K$,
\[
 (K+1)l_0-b_0=K+\tfrac12 C(2K+1-C)>0.
\]
Subtracting $q$ from both ranks preserves the desired strict
inequality. Thus even this slice contributes more than
$(a-1)l_0/b$. Adding \eqref{eq:tail} proves \eqref{eq:shadow} for
nonempty sparse $T$.

\paragraph{A sparse complement.}
Let $A=X\setminus\sh T$, $L=|A|=o(n^2)$ and $e=|\Gamma A|-L$.
Choose $\gamma>g_3(x)$ with $\gamma(x-1)<1$, possible by the
formula for $g_3$. We show that
\begin{equation}\label{eq:threegain}
 e\ge\gamma L/n-1/2-O(1/n).
\end{equation}
Slice by the largest part $n-s$. On a shallow slice the remaining
parts have sum $j_s=k-1-n+s$, and their width bound is inactive.
Increasing the larger of the two gives a horizontal injection. Each
occupied slice with $j_s$ odd gives a further image by increasing
the smaller part of its most balanced selected pair. Its new
smaller part exceeds every smaller part in the injection.

For an occupied even slice $s>0$ the preceding slice either supplies
this odd gain or is empty. In the latter case increase the largest
part at $s$ to produce a new image at $s-1$. Each extra image can
account for at most two occupied slices. If $h$ shallow slices
are occupied, only the initial one can remain unaccounted for. With
$D$ the tail size this gives
\begin{equation}\label{eq:occupied}
 e\ge (h-1)/2+(c/2)\sqrt D\,\one_{\{D\ge2\}}.
\end{equation}
Each shallow slice has size at most
$(x-1+o(1))n/2+1\le n/(2\gamma)$ for large $n$. Since $D=o(n^2)$,
the tail gain covers $\gamma D/n$ when $D\ge2$, and a singleton
costs at most $\gamma/n$. This proves \eqref{eq:threegain}.

Finally $|T|\le b-L-e$, so
\begin{equation}\label{eq:slack}
 b|\sh T|-(a-1)|T|\ge b-(b-a+1)L+(a-1)e.
\end{equation}
The right side is positive by \eqref{eq:threegain}, since
$(b-a+1)/(a-1)=(g_3(x)+o(1))/n<\gamma/n$ and
$b/(a-1)>1$. This finishes the two sparse cases.
\end{proof}

We will need the same slice count near a corner of a three-row
rectangle. Let $B$ be a family of size $l=o(v^2)$ at rank $v+j$
in $L(3,v)$, where $0\le j=o(v)$. Write $E=|\Gamma B|-l$.
Then
\begin{equation}\label{eq:capcorner}
 l\le C(j+1)+C(j+\sqrt l+1)E
\end{equation}
for an absolute constant $C$ along any such sequence. Indeed the
preceding argument for successors applies with residual sums $j+s$
and cutoff $O(\sqrt l+1)$. The initial slice has size at most $j+1$,
and at most $2E$ other shallow slices are occupied. To see the
latter assertion when the initial slice is empty, note that every
occupied slice is then accounted for by a gain. Each shallow slice
has size $O(j+\sqrt l+1)$. The tail has size at most
$1+(2/c)\sqrt l\,E$ by \eqref{eq:tail}, proving \eqref{eq:capcorner}.

\subsection{The induction on the height}

Let $m\ge4$ and assume the strict inequality in height $m-1$.
Along with it we prove the following assertion whenever $m\ge4$.
For every sparse sequence $A\subseteq X$ with $L=|A|\to\infty$,
eventually
\begin{equation}\label{eq:caplower}
 |\Gamma A|-L\ge\frac{b-a}{a}L .
\end{equation}
All assertions below about uniformity over shallow slices can be
tested by selecting a sequence of such slices and passing to a
subsequence.

\paragraph{Predecessors of a sparse family.}
For $|T|=o(b)$ use the smallest part $s$ as before. The horizontal
graph is the predecessor graph at rank $k-ms$ in $L(m-1,n-s)$.
Above its middle a downward matching gives ratio at least one.
At or below its middle the induction hypothesis gives a ratio at
least
\[
 1-\frac{g_{m-1}(x)+o(1)}n .
\]
Indeed the residual rank divided by its width tends to $x$, and
the loss of one divided by the upper rank size in
\eqref{eq:shadow} is $O_m(n^{-(m-2)})$. By \eqref{eq:capgap}
this ratio exceeds $a/b$ for large $n$. With \eqref{eq:tail}
we conclude $|\sh T|\ge(a/b)|T|$. In particular this proof covers
the extra central pair when $mn$ is odd.

\paragraph{Successors of a growing sparse family.}
Cut $A$ at largest part $n-s$. The horizontal graph is now at
rank $r=k-1-n+s$ in $m-1$ rows of width $v=n-s$. Its nonempty
shallow slices have nonnegative excess by the upward matching, since
\[
 (m-1)v/2-r=mn/2-k+1+n/2-(m+1)s/2>0
\]
for $s\le S=o(n)$ and large $n$. If the tail contains a fixed
positive fraction of $L$, its excess alone suffices, since
$L^p/(L/n)=n/L^{1/(m-1)}\to\infty$. Along a counterexample
sequence the tail must therefore have size $o(L)$.

Choose $\gamma>g_m(x)$, requiring also
$\gamma<g_{m-1}(x-1)$ if $x>1$, as permitted by \eqref{eq:capgap}.
Call a nonempty shallow slice of size $l$ deficient if its horizontal
excess is less than $\gamma l/n$. We show that such slices contain
only $o(L)$ points in total.

Consider first a sequence of deficient slices with $l\to\infty$.
If $x=1$, then $r=o(n)$ and the width bound is inactive.
Proposition~\ref{prop:smallfixed} gives excess
$\gg_m l^{1-1/(m-2)}$, which dominates $l/n$ since
$l=O_m((r+1)^{m-2})$. Thus $x>1$. Write $a',b'$ for the two
residual rank sizes, each of order $n^{m-2}$. By the unclipped
form of \eqref{eq:caprank},
\begin{equation}\label{eq:resgrowth}
 \frac{b'-a'}{a'}=\frac{g_{m-1}(x-1)+o(1)}n .
\end{equation}

If $l$ is at least a fixed positive fraction of $a'$, let $z$ be
the size of its horizontal shadow. The complement of that shadow
has at most $a'-l$ predecessors. The strict inequality in the
smaller rectangle gives
\[
 a'-l\ge \frac{a'-1}{b'}(b'-z),\qquad
 z-l\ge\frac{b'-a'}{a'}l-\frac{b'-z}{a'} .
\]
The subtracted term is $O_m(1)$, whereas $l/n\to\infty$.
This contradicts deficiency by \eqref{eq:resgrowth}.

We may now assume $l=o(n^{m-2})$. For $m-1\ge4$ apply the inductive
assertion \eqref{eq:caplower} to this slice, clipping the width at
$r+1$ if necessary. The two ranks are unchanged and the clipped
width is still of order $n$, so \eqref{eq:resgrowth} again gives
a contradiction. For $m-1=3$ and $r<v$, the unrestricted
projection bound gives excess $\gg\sqrt l$, also sufficient.

The only remaining possibility for unbounded deficient slices is
$m=4$, $x=2$ and $r\ge v$. Here $j=r-v$ satisfies
$0\le j\le2S$. The positive-density case already excluded gives
$l=o(n^2)$ uniformly for these slices. By \eqref{eq:capcorner},
\[
 l\le C(2S+1)+C(2S+\sqrt l+1)\gamma l/n
   = C(2S+1)+o(l).
\]
Thus their sizes are $O(S+1)$. Outside this case the sizes are
uniformly bounded, since otherwise we could choose a sequence
tending to infinity as above. The total number of points in
deficient slices is consequently $O_m(S+1)=o(L)$ in the ordinary
case and $O((S+1)^2)=O(L^{2/3})=o(L)$ in the four-row case.
The total excess is at least $\gamma(L-o(L))/n$, proving
\eqref{eq:caplower}.

\subsection{Tight families of bounded size}

A failure of normalized matching must now have
$b-|T|=o(b)$ and $A=X\setminus\sh T$ sparse. It gives
\begin{equation}\label{eq:almosttight}
 |\Gamma A|\le b-|T|<(b/a)|A|.
\end{equation}
By \eqref{eq:caplower}, $|A|$ must be bounded. This conclusion
is uniform for sufficiently large $k/(w+1)$, since unbounded
sizes at arbitrarily large ratios would give a sequence with
$|A|\to\infty$. We next determine all such small families with
zero excess, without assuming Hall's condition in the exterior.

\begin{lemma}\label{lem:boundedrigid}
Fix $m\ge4$ and $K$. For sufficiently large $k/(w+1)$ in the
range $k\le\lceil mn/2\rceil$, every $A\subseteq X$ with
$|A|\le K$ has $|\Gamma A|\ge|A|$. Equality holds precisely
when $A\subseteq D$.
\end{lemma}
\begin{proof}
First use the full ranks. Join two vertices of $A$ if they have
a common successor. Components have disjoint shadows and each
has nonnegative excess by the rank matching. Suppose a component
$C$ is tight, meaning that it has zero excess. If every first part
in $C$ is less than $n$, Proposition~\ref{prop:smallfixed} forces
$C$ to consist of a constant tuple.

Otherwise choose $\lambda\in C$ with $\lambda_1=n$, and put
$h=\lfloor m/2\rfloor$. Since $\lambda_{h+1}\le(k-1)/(h+1)$,
some gap $\lambda_i-\lambda_{i+1}$ with $i\le h$ is at least
\[
 \frac{n}{h}\left(1-\frac{m}{2(h+1)}\right).
\]
Adjacent vertices differ by at most one in each coordinate.
The gap can decrease by at most $2(K-1)$ along a simple path,
so it is positive throughout $C$. Adding to row $i+1$ gives
an injection of $C$ onto its entire shadow by tightness.

Fix any prefix of length $i$ occurring in $C$. The remaining
$m-i\ge2$ rows have fixed sum. Choose a tail with smallest first
entry among these tails. If it is nonconstant, increment its first
shorter entry. The preimage under the injection would have the
same prefix and a smaller leading tail entry. Thus the chosen
tail is constant. If the prefix has a row below $n$, increase its
first such row on this member. The image has constant tail, whereas
every image of the injection has a unique largest tail entry.
Consequently every prefix is $n^i$. Since $k-1<mn/2$, we have
$i<m/2$ and hence $m-i\ge3$. The tails now form a tight family
with unrestricted increments in $m-i$ rows. By
Proposition~\ref{prop:smallfixed} they are constant. This proves
the full-rank assertion, the converse following from Hall's
inequality and the degree bound.

For $w>0$ still form components using the original successors.
A component losing none of its neighbors is covered by the full-rank
argument. If it loses a neighbor, some member has spread $w+1$.
All members then have spread at most $w+1+2(K-1)$ and first part
at most $(k-1)/m+w+1+2(K-1)<n$ for large $k/(w+1)$.
Lemma~\ref{lem:extproj} gives nonnegative excess in the exterior
and allows equality only for the indicated degree-one singleton.
Summing over the components proves necessity and the inequality.
For $A\subseteq D$ the reverse inequality follows by counting its
outgoing edges.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:exterior}]
For $m\ge4$, Lemma~\ref{lem:boundedrigid} and
\eqref{eq:almosttight} imply, for a violation,
\[
 |A|\le|\Gamma A|\le b-|T|<(b/a)|A|=|A|+o(1).
\]
The three integers coincide. Thus $b>a$, $A$ is a nonempty
subset of $D$ and $T=Y\setminus\Gamma A$. Moreover,
\[
 b|\sh T|-(a-1)|T|=b-(b-a+1)|A|>0
\]
by boundedness and \eqref{eq:caprank}. For every other nonempty
family the strict inequality follows from normalized matching.
This closes the induction, with Lemma~\ref{lem:strict3} as its base.
All the estimates hold for a common sufficiently large $C_m$ by
the sequence argument.

We now have a matching saturating $X$ by Theorem~\ref{th:extend}
and its network argument. For every $S\subseteq D$ the unique
successors are distinct. Any other vertex of $X$ has a successor
outside $\Gamma S$ by Hall applied after adjoining that vertex.
Thus $Y\setminus\Gamma S$ has size $b-|S|$ and shadow $X\setminus S$.
For $b>a$ these are violations whenever $S\ne\varnothing$, proving
\eqref{eq:exceptions}. The largest deficit and smallest ratio
occur for $S=D$, giving \eqref{eq:maxdef} and \eqref{eq:bestload}.
For $a=b$ a perfect matching gives both formulas. The denominator
is positive for large ratios, as is also seen from the description
of $D$ below.

Complementation preserves both regions. Start at the middle with
singletons or a perfect matching, and iterate Theorem~\ref{th:extend}
as far as $H$. This gives the asserted SCD.
\end{proof}

For clarity the exceptional vertices can be listed explicitly.
Return to the original width and put $r=k-1$. Each distinct part
below $n$, including zero if present, gives one upward move.
In the full ranks the set is therefore
\begin{equation}\label{eq:wallpoints}
 D_0=\{(n^t,v^{m-t}):0\le t<m/2,\ 0\le v<n,\ tn+(m-t)v=r\},
\end{equation}
where $t,v$ are integers. For $w>0$ the constant tuple is removed
if present. Every member with $t>0$ has spread greater than $n/2$
and retains its successor. A new degree-one vertex must have
spread $W=w+1$. Its first part is below $n$, and only the increment
of a unique minimum can be lost. Hence the only additional possibility
is $(v^{m-1},v-W)$ with $mv-W=r$. For sufficiently large $k/(w+1)$
the integrality of $v=(k+w)/m$ guarantees $W\le v<n$. In particular
\[
 M=|D_0|-\one_{\{m\mid k-1\}}+\one_{\{m\mid k+w\}}\qquad(w>0).
\]
The number of exceptional vertices stays bounded independently of
the band width.

\section{Completing matchings in the band}\label{sec:plateau}

The exterior can now be set aside. Within the band, every path
must go all the way across the interval, since the full layers
$Q_r$ have equal size. We need perfect matchings in which several
small groups of edges have been chosen in advance. A local choice
can isolate a vertex elsewhere in the graph. We will use a
fractional matching to measure precisely what such a choice costs
in Hall's inequality.

\subsection{Expansion of cyclic layers}

Use the residue model of Lemma~\ref{lem:residues}. Fix
$m\ge3$, let $w$ tend to infinity through integers coprime to $m$,
and write $X=Q_r$, $Y=Q_{r+1}$. Write $N(A)$ for the neighbors
of $A\subseteq X$ and $E(A)=|N(A)|-|A|$. Here and below the
estimates are uniform in $r$. Put $d=m-1$, $p=1-1/d$.

\begin{lemma}\label{lem:cyclicexp}
For all sufficiently large $w$ there is a perfect matching between
$X$ and $Y$. If $\varnothing\ne A\ne X$ and $E(A)=0$, then either
$A$ is the singleton constant multiset or $Y\setminus N(A)$ is the
singleton constant multiset. There are constants $c>0$ and $K$
depending only on $m$ such that
\begin{equation}\label{eq:fastmargin}
 E(A)\ge c\min(|A|,q-|A|)^p
 \qquad\text{when }\min(|A|,q-|A|)\ge K .
\end{equation}
\end{lemma}
\begin{proof}
Negating residues reverses the graph, so the same arguments apply
to predecessors. Consider sequences of sets of size $s=|A|$,
passing to subsequences as needed.

If $s=o(q)$, choose a cyclic interval of representatives so that
at most $ms/w$ members contain its largest representative. Such a
choice exists by averaging. Discard these members and translate
the representative interval to $[0,w-1]$. In the remaining set no
increment wraps around. Its tuples split into at most $m$ ordinary
ranks, since the sums are congruent modulo $w$ and lie between
$0$ and $m(w-1)$. The shadows of distinct ranks are disjoint.
For $s\to\infty$ the largest rank and
Proposition~\ref{prop:smallfixed}, with the first-row injection on
the other ranks, give
\[
 E(A)\ge c' s^p-ms/w\gg_m s^p,
\]
since $s^{1/d}=o(w)$. For bounded $s$ no discard is needed.
Equality for a nonempty set requires each occupied rank to be a
constant singleton. Only one constant multiset has the given
residue sum.

If $s/q$ tends to a point of $(0,1)$, lift $A,N(A)$ to labelled
tuples $U,V$. Deleting the last coordinate identifies each labelled
layer with $G=(\Z/w\Z)^d$. In these coordinates $V=U+\Vset_d$.
Writing $z\in G$ as a sum of at most $dw$ positive unit steps and
using translation invariance gives
\[
 |(U+z)\setminus U|\le dw(|V|-|U|).
\]
The left side averages to $|U|(1-|U|/|G|)\gg w^d$ since
$|U|\ge s$ and $|G|-|U|\ge q-s$. Thus the identity term in
Burnside's formula for $m!E(A)$ is $\gg w^{m-2}$. A permutation
with a fixed index contributes nonnegatively by incrementing that
index. A permutation with no fixed index has at most
$\lfloor m/2\rfloor$ cycles and fixes at most
$m w^{\lfloor m/2\rfloor-1}$ tuples on one layer. Indeed the sum
determines the last cycle value up to at most $m$ choices.
This error has smaller order. We conclude $E(A)\gg q^p$ along
the sequence.

Finally let $t=q-s=o(q)$ and $B=Y\setminus N(A)$. Its reverse
shadow lies in $X\setminus A$, and $|B|\le mt$ since each target
has a predecessor and each source has at most $m$ neighbors.
For bounded $t$ apply the bounded-set argument in reverse to $B$,
using $E(A)=t-|B|$. For $t\to\infty$ either $E(A)\ge t/2$ or
$|B|\ge t/2$ and reverse expansion gives $E(A)\gg_m t^p$.

These cases imply Hall's inequality and the tight-set assertion
for all sufficiently large $w$. If no uniform constants existed
in \eqref{eq:fastmargin}, one could take $\min(s,q-s)\to\infty$
with the ratio of $E(A)$ to its asserted power tending to zero.
A convergent subsequence of $s/q$ contradicts one of the three cases.
\end{proof}

\subsection{A fractional matching in separated coordinates}

Choose a labelled center $z$ whose residues have pairwise circular
distances at least $w/(2m)$. Restrict the $i$th residue to the arc
of radius $w/(10m)$ about $z_i$. These arcs are disjoint, so the
multiset itself determines the labels. We call this region a
\emph{chart}. Use as coordinates the integer shifts from $z$ of
the first $d$ residues. The layer sum determines the last residue.
In these coordinates use the maximum norm.

In a box of fixed radius $R$ about a chart point, the last residue
of each vertex on either layer is at circular distance at most
$dR+1$ from the last residue of the center. For large $w$
the arcs may be enlarged by this fixed amount and a further constant
to include every neighbor. Thus locally the graph has two copies
of $\Z^d$ with displacements
\[
 u\longmapsto u+v,\qquad v\in\Vset_d=\{0,e_1,\ldots,e_d\}.
\]
The zero displacement increments the last residue.

\begin{lemma}\label{lem:weight}
There is a $\delta>0$ depending only on $m$ and a doubly stochastic
weighting $W$ of the incidence graph such that all edges in a chart
and its fixed-radius neighborhoods have weight at least $\delta$.
For any fixed radius the conclusion holds for all sufficiently
large $w$.
\end{lemma}
\begin{proof}
Let $s(x)$ be the minimum circular distance between two residues
of a source $x$, counting repetitions. Let $f(x)$ be zero for
$s(x)/w\le1/(10m)$, one for $s(x)/w\ge1/(5m)$, and linear in
between. In the chart the separation is at least $3w/(10m)$,
so $f=1$ also in any fixed neighborhood for large $w$.
Whenever $f(x)>0$, $x$ and its neighbors have degree $m$.
Sources sharing a target have $f$-values differing by $O_m(1/w)$.

Reserve $\delta f(x)$ on every edge from $x$, with $\delta\le1/m$.
The residual row and column demands are nonnegative. Cancelling
the reserved weights on edges out of $A$ in the transport
inequalities leaves precisely
\begin{equation}\label{eq:reserved}
 \delta F(A)\le E(A),\qquad
 F(A)=\sum_{\substack{x\notin A,\ y\in N(A)\\x\sim y}} f(x).
\end{equation}
To estimate $F$, fix a perfect matching $M_0$ from
Lemma~\ref{lem:cyclicexp}. For any target $y$,
\[
 \sum_{x\sim y} f(x)=m f(M_0^{-1}y)+O_m(1/w).
\]
A target of degree less than $m$ sees only zero weights.
Sum over $N(A)$ and subtract $m\sum_{x\in A}f(x)$.
The matching accounts for all of $A$ and at most $E(A)$ further
sources. Alternatively subtract the sum over $Y\setminus N(A)$
from $m\sum_{x\notin A}f(x)$. Taking the better bound gives
\[
 F(A)\le mE(A)+O_m\bigl(\min(|A|,q-|A|)/w\bigr),
\]
since $|A|\le |N(A)|\le m|A|$. For $0<t\le q$ one has
$t/w\ll_m t^p$. Thus the error is $O_m(E(A))$ by
\eqref{eq:fastmargin} for large minima and by integrality for
bounded minima with $E(A)>0$.

For a tight constant singleton, every source reaching its unique
neighbor has two residues at circular distance at most two.
In the dual tight case the sole source outside $A$ is the unique
predecessor of a constant multiset. In each case $F(A)=0$, as
also for $A=\varnothing,X$. A sufficiently small fixed $\delta$
therefore satisfies \eqref{eq:reserved} for every $A$, and the
remaining demands can be filled.
\end{proof}

\subsection{Simultaneous completion}

\begin{lemma}\label{lem:simultaneous}
There is a constant $D=D(m)$ with the following property for all
sufficiently large $w$. Prescribe a matching in a single chart
between two successive layers and partition it into groups of at
most three edges. Sources in different groups must be at distance
at least $D$. For $m=3$, if a group has three edges, require that
every common predecessor of its three targets be among its sources
and every common successor of its three sources be among its targets.
Then the matching extends to a perfect matching. There is no bound
on the number of groups or on their individual diameters.
\end{lemma}
\begin{proof}
Write $S,T$ for the prescribed sources and targets. Given
$A\subseteq X\setminus S$, color $A$ and $N(A)$ red and the other
vertices blue. Every edge with different colors goes from blue to
red. Since the row and column sums of $W$ are one,
\begin{equation}\label{eq:color}
 E(A)=\sum_{\substack{x\ {\rm blue},\,y\ {\rm red}\\x\sim y}}W_{xy}.
\end{equation}
Hall's inequality after deleting $S,T$ requires $E(A)\ge|T\cap N(A)|$.
We will account for each red prescribed target using only weights
near its group.

\paragraph{Disjoint boxes.}
Choose an integer $J>4/\delta+4$ and put $D=20J$, with $\delta$
as in Lemma~\ref{lem:weight}. Start a closed box of radius $J$
about each prescribed source, using both copies of the coordinates.
Within a group merge intersecting boxes until the boxes are
disjoint. For radii $R_1,R_2$ keep the first center and take radius
$R_1+2R_2$. This contains both boxes and keeps every assigned source
within distance $R-J$ of the new center for the resulting radius $R$.
There are at most three sources per group, so the final radii are
at most $9J$. Centers are original sources and $D>18J$, so different
groups have disjoint boxes. Each assigned target lies within
distance $R-J+1$. We now take $w$ large enough for these boxes
and their neighbors to have the local description and weight bound.

\paragraph{Hall's inequality inside a box.}
Let $S_0,T_0$ be the endpoints assigned to a box, of common size
$h\le3$. Every set $B$ of sources in the box disjoint from $S_0$
has at least $|B|$ neighbors outside $T_0$, counting its entire
neighborhood. The reverse assertion holds as well. Indeed the
neighborhood is $B+\Vset_d$ or $B-\Vset_d$. For a singleton the
excess is $m-1$, and the only difficulty is $h=m=3$, exactly the
additional hypothesis. For $|B|\ge2$ the excess is at least $2m-3$.
Order the points of $B$ lexicographically. The first two translates
intersect in at most one point, since every nonzero directed
difference in $\Vset_d$ has a unique representation. Each further
translate increases the maximum. This proves the assertion since
$2m-3\ge3$.

\paragraph{Accounting for the red targets.}
If a box contains at least $4/\delta$ edges of different colors
with both ends in the box, their weight already exceeds $h$.
Otherwise, among the $J-1$ shells of maximum radii
$R-J+2,\ldots,R$ about the center, some shell contains no such
edge with both ends on it. This shell is monochromatic. Indeed
the boundary of an integer cube is connected by unit steps for
$d\ge2$, and the displacements $0,e_1,\ldots,e_d$ connect the
two copies along those steps. The strict interior of the shell
contains all assigned endpoints. A step in either direction from
the interior cannot go beyond the shell.

If the shell is blue, let $A_0$ be its interior red sources.
Their neighbors lie in the interior, and every interior red target
has one of these sources as a predecessor. All edges contributing
to \eqref{eq:color} at these targets lie in the box. Their weight
is $|N(A_0)|-|A_0|$, at least $|N(A_0)\cap T_0|$ by the local
inequality.

If the shell is red, let $K,L$ be the interior blue sources and
targets. Then $S_0\subseteq K$ and all predecessors of $L$ lie
in $K$. No blue target outside the interior can be adjacent to
$K$. The weight from $K$ to red targets is therefore $|K|-|L|$.
Applying the reverse local inequality to $L\setminus T_0$ gives
\[
 |K\setminus S_0|\ge |L\setminus T_0|,\qquad
 |K|-|L|\ge |T_0|-|L\cap T_0|.
\]
This again counts every red prescribed target in the box. The
weights used in distinct boxes are disjoint, so summation proves
the required Hall inequality.
\end{proof}

\section{Permuting paths in the band}\label{sec:gridroute}

We now use Lemma~\ref{lem:simultaneous} to change the permutation
of paths crossing a sequence of full layers. The duration of the
construction must be linear in $w$. There are of order $w^{m-1}$
paths, so a construction that moves them one at a time would be
too slow.

\begin{samepage}
\begin{lemma}\label{lem:routegroup}
For fixed $m\ge3$ there are constants $B,\kappa>0$ such that for
all sufficiently large $w$ coprime to $m$ the following holds.
On any interval of full band layers with at least $Bw$ transitions
there is a reference bijection $\phi$ between the boundary layers
and a set of at least $\kappa w^{m-1}$ initial vertices such that
every $\phi\circ\eta$, with $\eta$ an even permutation supported on
that set, is realized by successive perfect matchings.
\end{lemma}
\end{samepage}

\subsection{A cycle on three paths}

We work again with all $m$ labelled residues. In a separated chart
rename the coordinates so that the desired line has direction
$e_1-e_2$. With $J=e_1+e_2+e_3$ start at
\[
 x=z,\qquad y=z+e_1-e_2,\qquad u=z+e_2-e_1 .
\]
The three columns below give paths relative to $z$. Each step adds
a unit vector.
\begin{equation}\label{eq:table}
\begin{array}{c@{\qquad}ccc}
 \toprule
 t&x&y&u\\
 \midrule
 0&0&e_1-e_2&e_2-e_1\\
 1&e_3&e_1&e_2\\
 2&e_3+e_1&e_1+e_2&e_2+e_3\\
 3&2e_3+e_1&J&2e_2+e_3\\
 4&J+e_3&J+e_1&J+e_2\\
 5&J+e_3+e_1&J+2e_1&J+2e_2\\
 6&2J&2J+e_1-e_2&2J+e_2-e_1\\
 \bottomrule
\end{array}
\end{equation}
Between rows $1$ and $2$ one may replace
$e_i\mapsto e_i+e_{i+1}$ by $e_i\mapsto e_{i-1}+e_i$,
using cyclic indices in $\{1,2,3\}$. This sends the label in
column $x$ to column $u$, that in $u$ to $y$, and that in $y$
to $x$. In particular the two options use exactly the same
vertices in every layer. After row $6$ increase each of the three
paths twice in each remaining coordinate $4,\ldots,m$. The total
displacement of each reference column after $2m$ steps is
$2\,\one=(2,\ldots,2)$.

For three rows the additional condition in
Lemma~\ref{lem:simultaneous} explains the choice of the middle
entry at time $3$. Taking coordinatewise minima and maxima in
\eqref{eq:table} gives the complete list of common neighbors
relevant to the six transitions. The targets at time $1$ have
common predecessor $z$, the sources at time $2$ have common
successor $z+J$, and the targets at time $4$ have common
predecessor $z+J$. All three neighbors occur in the adjacent
prescribed row. Indeed a common predecessor must be at most the
coordinatewise minimum and have sum one less, with the reverse
test for a successor. The remaining triples pass neither test
in the relevant direction.

\subsection{Parallel cycles at a larger spacing}

Let $M>D+100m$ be an integer, with $D$ from
Lemma~\ref{lem:simultaneous}. For a starting rank $r$, choose a
labelled center $x^\circ$ with residue sum $r$ modulo $w$ and
circular separations at least $\lfloor w/m\rfloor$. One may
translate the residues $\lfloor iw/m\rfloor$, $0\le i<m$, by a
common amount since $m$ is invertible modulo $w$. Let $s$ be the
largest even integer at most $w/(100m^2M)$. Use the grid
\begin{equation}\label{eq:grid}
 x^\circ+M\sum_{i=1}^{d}v_i(e_i-e_m),
 \qquad 0\le v_i<s,\quad v_i\in\Z,\qquad d=m-1.
\end{equation}
It has $s^d\gg_m w^d$ positions. At time $t$ the chart is
centered at $x^\circ+\lfloor t/m\rfloor\one$. The center fixes
the arcs, and the layer sum determines the last residue.

A phase consists of disjoint consecutive triples parallel to
one grid axis. To perform an optional cycle on a triple, rename
coordinates $i,m$ as $1,2$ for the local calculation. The chart
projection still uses the original coordinate order. Starting at
$z,z\pm M(e_1-e_2)$, bring the outer points to unit spacing with
the following block of $m$ steps. At the center increase each
coordinate once in a fixed order. At the positive endpoint replace
the increment in coordinate $1$ by one in coordinate $2$. At the
negative endpoint replace the increment in coordinate $2$ by one
in coordinate $1$. Relative to the moving center, each endpoint
at distance $h\ge2$ along the line stays at that distance until
its replacement and then has distance $h-1$. Thus all three points
remain distinct and collinear. Reversing the replacements increases
the spacing and also works from $h=1$. Collinear triples have
neither a common predecessor nor a common successor, since the
extreme points differ by at least two unit transfers.

Use $M-1$ inward blocks, the $2m$ steps of \eqref{eq:table} with
their remaining increments, and $M-1$ outward blocks. At every
idle grid point increment each coordinate once per $m$ steps.
After $2mM$ steps the grid has translated by $2M\one$ and each
active triple has independently undergone either its cycle or the
identity in the translated coordinates.

To check simultaneous completion, take one group for each active
triple and one for each idle position. The projected line segments
of distinct groups are at distance at least $M$, since they are
parallel and each active segment contains precisely its three grid
points. In the moving chart the deviations from these segments
are at most $10m$ in each coordinate. At block boundaries the
approaching and receding points are on the segments, and within
a block the additional displacement is bounded by $2m+2$, also
for the central operation. The last coordinate is covered by the
bound $dMs+10m<w/(10m)$ for large $w$. Thus every prescribed
edge lies in the chart and distinct groups are separated by more
than $D$. Lemma~\ref{lem:simultaneous} completes the matching at
each transition. The sets of prescribed sources and targets are
independent of the choices. We may therefore keep the matching
on their complements fixed throughout. In particular no label
outside the grid can enter the prescribed paths.

\subsection{A schedule for even permutations}

We give a schedule of $O_m(s)$ phases, fixed before the permutation
is chosen. The freedom to turn off each individual cycle is
important, since even idle positions have specified trajectories.

\begin{lemma}\label{lem:schedule}
On $\{0,\ldots,s-1\}^d$, with $d\ge2$ and $s\ge4$ even, every
even permutation can be performed in $O_d(s)$ fixed phases of
optional cycles on disjoint consecutive triples. In each phase
all triples are parallel to one axis.
\end{lemma}
\begin{proof}
First allow optional adjacent transpositions. On a line, alternate
the two matchings of adjacent pairs with even and odd left index,
sorting the labels by destination. There are at most $2s$ phases.
It suffices to sort binary strings. Thresholding commutes with
every comparator, and any inversion survives a threshold between
its two labels. In a binary string the only exchange is
$10\mapsto01$, so equal labels retain their relative order.
Number the ones from right to left and the zeros from left to right.
An initially inverted pair of indices $i,j$ crosses by phase
$2(i+j)$. By induction all initially intervening ones have crossed
that zero and all intervening zeros have crossed that one by phase
$2(i+j-1)$. No new label can enter between the pair before it
crosses, since ones move only right and zeros only left. If still
inverted the pair is now adjacent and crosses within two phases.
Here $i+j\le s$.

For higher dimensions form a bipartite multigraph on input and
output lines parallel to the first axis. Each label joins its two
lines. This graph is $s$-regular, so repeated perfect matchings
give an edge coloring with $s$ colors. First permute each input
line to put its labels at the first coordinates given by their
colors. Within each perpendicular slice every output line is now
requested once. Route to those lines by induction, then finish
on each output line. All slices use the same schedule. The bound
is $2s(2d-1)$ phases, with all comparator positions fixed.

\paragraph{Even permutations in a square.}
The cycles on consecutive horizontal and vertical triples of a
$4$ by $4$ square generate its alternating group. More generally
the cycles of a connected family of triples generate the alternating
group on their union. Start with one triple and adjoin intersecting
triples successively. If a triple adds one point, conjugate by the
old alternating group and take inverses to obtain cycles on the
new point and any two old points, using transitivity on unordered
pairs. If it adds two points $b,c$, conjugation gives $(a\,b\,c)$
for each old $a$. Multiplying one by the inverse of another gives
a cycle on two old points and $b$. Adjoin $b$ and then $c$ by the
one-point argument. The triples in the square are connected in
this sense.

Fix one available orientation per triple. Its inverse is its
square, so there is a finite list of optional generators realizing
every even permutation of the square. For example, take a word
in the available generators for each group element and concatenate
these words, enabling just the one required. The list has constant
length independent of $s$.

\paragraph{Simulating the transpositions.}
Pair adjacent slots along the first axis into blocks of size two.
Run the comparator schedule on a virtual grid with ordered labels.
On the actual grid maintain the same \emph{unordered} pair of labels
in each block. A comparator within a block needs no action. For
two blocks the required unordered outputs can always be obtained
by an even permutation of the four slots, since a flip within one
output block reverses the sign without changing the two sets.

The two blocks for an adjacent comparator fit in a $4$ by $4$
coordinate square inside the grid, using an additional axis if
they lie on one line. Perform the even permutation there while
returning every auxiliary slot. For one comparator phase choose
all squares in advance, including those where no swap will be
needed. Color them with a bounded number of colors so that squares
of one color are disjoint and have the same pair of axes. Indeed
a square meets only a bounded number of chosen squares at fixed
$d$, since each comparator lies in its square and each slot takes
part in at most one comparator. Greedy coloring followed by
separation by axes suffices. Process the colors in order, updating
the virtual labels in the same order. This is legitimate even when
different comparators involve the same block, because the virtual
comparators act on disjoint slots. Within a color use the same
ordered list of generators on every square. Each step then uses
parallel triples only.

At the end the actual and desired orders differ by within-block
flips. Their number is even, since the desired permutation and
every actual move are even. On the rectangular grid of blocks
choose a fixed spanning tree. Any even set of vertices is the sum
modulo two of the endpoint sets of some tree edges, as is seen by
eliminating leaves toward a root. Each such edge calls for the two
flips of its adjacent blocks, an even permutation in a square.
These double flips commute. The same coloring argument, now using
bounded tree degree, implements this correction in a bounded
number of phases. The total is $O_d(s)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:routegroup}]
Apply Lemma~\ref{lem:schedule} on \eqref{eq:grid} and implement
each phase in $2mM$ transitions. The total is $O_m(w)$.
With every cycle turned off we obtain the reference bijection.
Turning on the required cycles precomposes it by the requested even
permutation, since the matchings away from the grid trajectories
are fixed. Append arbitrary fixed perfect matchings on any unused
transitions. This only changes the reference bijection.
\end{proof}

\subsection{The sign in three rows}

For $m=3$ the parity restriction has a geometric explanation.
Between any two fixed successive full layers all perfect matchings
have the same sign, for fixed orderings of the layers. Place a
source $\lambda$ at $\lambda-(r/3)\one$ and a target $\mu$ at
$\mu-((r+1)/3)\one$. Without order and spread restrictions the
sources form a translate of the triangular lattice generated by
$e_1-e_3,e_2-e_3$. The targets are centers of triangles of one
orientation, each joined to its three corners. This gives the planar
honeycomb graph. Both layers are cut out by the same convex triangle
$t_1\ge t_2\ge t_3$, $t_1-t_3\le w$ in the plane of zero sum.
In particular the interior of a simple cycle retains all its vertices
and is tiled by whole hexagons.

On an alternating cycle of length $2l$ in the difference of two
perfect matchings, the $I$ strictly interior vertices are matched
to one another by planarity. Thus $I$ is even. Counting the $F$
hexagons and $E$ edges on and inside the cycle gives
\[
 6F=2E-2l,\qquad I+2l-E+F=1,\qquad I+l-2F=1.
\]
Hence $l$ is odd. The cycle changes the matching by an even
permutation. The same sign constraint persists across successive
full layers. The unselected vertices in the final step of
Proposition~\ref{prop:sharpamp} are what allow us to remove it.

\section{Prescribing the endpoints and counting the chains}\label{sec:finish}

A cycle on three paths served to change a boundary bijection.
Two copies of the same construction can instead change the
interior edges while leaving the entire boundary bijection fixed.

\begin{lemma}\label{lem:blocks}
For all sufficiently large $w$ coprime to $m$, in any $4m$
consecutive transitions of full band layers there are
at least $2^{s^d}$ different lists of perfect matchings with one
and the same endpoint bijection, where $s$ is the side of
\eqref{eq:grid}.
\end{lemma}
\begin{proof}
At every grid point $z$ take the unit triple
$z,z\pm(e_1-e_2)$ and run the $2m$-step construction
\eqref{eq:table} twice, the second time centered at $z+2\,\one$.
These are unit triples about widely separated centers, so there
is no need to change their spacing. The same separation and chart
bounds as for a phase apply. At each step fix a single completion
of the matching off the prescribed vertices.

On each triple enable the cycle exactly once, choosing the first
or the second copy independently. In the translated coordinates
the two copies act by the same cycle, so the product on the triple
is independent of this choice. The other paths use fixed edges.
Reversing one choice replaces the three edges from row $1$ to
row $2$ in each copy, six edges in all. These changes use disjoint
sets of vertices on different triples and never touch either
boundary layer of the block. Thus the $s^d$ binary choices give
distinct edge sets and the same bijection on the entire layer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:wide}]
Take an integer $A>\max(m,C_m)$, with $C_m$ from
Theorem~\ref{th:exterior}. For $B$ as in Lemma~\ref{lem:routegroup}
choose $\eps>0$ so small that
\[
 A\eps<1,\qquad (2A+B)\eps<m/2.
\]
Let $w$ be the largest integer at most $\eps n$ congruent to
$1\bmod m$, and put $H=A(w+1)$. For large $n$ we have $H\le n$.
All band layers on $[H,N-H]$ are full, and the exterior there has
an SCD. Fix such a decomposition.

Use the first $\lceil Bw\rceil$ transitions of the band for
Lemma~\ref{lem:routegroup}. At least $mn/3$ transitions remain
for large $n$. Reserve $\lfloor n/12\rfloor$ consecutive blocks
of $4m$ transitions for Lemma~\ref{lem:blocks}. On each block
choose one reference list from the lemma. Use fixed perfect matchings
on all remaining transitions. Concatenation is possible at every
boundary because both matchings cover the entire shared layer.

The band paths and exterior chains together give an SCD on
$[H,N-H]$. Relative to its reference pairing, the proportion of
free endpoints up to parity is at least
\[
 \frac{\kappa w^d}{|P_H|}
 \ge\kappa\left(\frac{w}{H+1}\right)^d
 \ge\frac{\kappa}{(2A+1)^d},
\]
since the first $d$ parts determine the last. Choose a fixed
$0<\rho<1$ below this bound. The case $w=0$ of
Theorem~\ref{th:exterior} supplies \eqref{eq:shadow} on the full
ranks required in Proposition~\ref{prop:sharpamp}. Since
$H\sim A\eps n$, \eqref{eq:freerange} contains all
$0\le R\le c_m n$ for any fixed
\[
 0<c_m<A\eps\bigl(1-(1-\rho)^{1/d}\bigr)
\]
and all sufficiently large $n$. Apply the proposition to realize
the requested $\sigma$, retaining the exterior and the reference
lists on the reserved blocks.

Now replace the list on each block independently by any of the
lists from Lemma~\ref{lem:blocks}. Each path through a block still
joins exactly the same two vertices. Thus the chosen $\sigma$ and
all edges outside the blocks remain unchanged. An SCD determines
its edges, so this produces at least
\[
 2^{\lfloor n/12\rfloor s^d}=\exp(\Omega_m(n^m))
\]
distinct decompositions, since $s\gg_m w\gg_m n$. The
$\lfloor n/12\rfloor s^d$ changes have disjoint supports even
across consecutive blocks, by the boundary assertion in the proof
of Lemma~\ref{lem:blocks}. Conversely, at
each of the $\binom{n+m}{m}$ vertices one can record a successor
or the end of a chain. There are at most $m+1$ choices per vertex,
giving the uniform upper bound in \eqref{eq:count}.

For the two given systems of injections, pair the final vertices
within corresponding groups of starting ranks as in
Section~\ref{sec:intro}. Fix this one compatible $\sigma$.
Adjoining the given paths to each decomposition counted for
$\sigma$ preserves symmetry and distinctness. The same upper
bound applies on the full lattice.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For $m\ge3$ take $R=0$ in Theorem~\ref{th:wide}. In two rows,
for $0\le j\le\lfloor n/2\rfloor$ take the chain from $(j,j)$
to $(n-j,j)$ and then to $(n-j,n-j)$, changing one part at a
time by units. Its endpoint ranks are $2j$ and $2n-2j$. The
unique chain containing $(a,b)$ has $j=\min(b,n-a)$. One row
already forms a chain.
\end{proof}

For fixed $m\ge3$ and sufficiently large $n$, let $R_m(n)$ be
the greatest integer $R\le N/2$ at which every boundary bijection
is attainable. The construction and
\eqref{eq:depthbound} give
\[
 0<c_m\le\liminf_{n\to\infty}\frac{R_m(n)}n
 \le\limsup_{n\to\infty}\frac{R_m(n)}n\le\frac{m}{m+1}.
\]
The upper bound tests comparability one pair at a time. The lower
bound comes from routing all the pairs simultaneously. It remains
to determine whether $R_m(n)/n$ tends to $m/(m+1)$. The construction
also gives no uniform width threshold as the height increases.


\clearpage
\begin{thebibliography}{BDU26}

\bibitem[BDU26]{bdmu}
A.~Bingham, N.~F.~D\'iaz Morera and \"O.~U\u{g}urlu.
\emph{On symmetric chain decompositions for Bruhat--Chevalley posets}.
2026. \href{https://arxiv.org/abs/2611.12707}{arXiv:2611.12707}.

\bibitem[Dor26]{dorward}
R.~Dorward.
\emph{On the number of symmetric chain decompositions of the
minuscule lattices $L(m,n)$ and $M(n)$}.
2026. \href{https://arxiv.org/abs/2606.15891v2}{arXiv:2606.15891v2}.

\bibitem[Gri77]{griggs}
J.~R.~Griggs.
\href{https://doi.org/10.1137/0132068}{Sufficient conditions for a symmetric chain order}.
\emph{SIAM J. Appl. Math.} \textbf{32} (1977), 807--809.

\bibitem[Lin80]{lind}
B.~Lindstr\"om.
\href{https://doi.org/10.1016/S0195-6698(80)80022-9}{A partition of $L(3,n)$ into saturated symmetric chains}.
\emph{European J. Combin.} \textbf{1} (1980), 61--63.

\bibitem[LW49]{lw}
L.~H.~Loomis and H.~Whitney.
\href{https://doi.org/10.1090/S0002-9904-1949-09320-5}{An inequality related to the isoperimetric inequality}.
\emph{Bull. Amer. Math. Soc.} \textbf{55} (1949), 961--962.

\bibitem[Sta80]{stanley}
R.~P.~Stanley.
\href{https://doi.org/10.1137/0601021}{Weyl groups, the hard Lefschetz theorem, and the Sperner property}.
\emph{SIAM J. Algebraic Discrete Methods} \textbf{1} (1980), 168--184.

\bibitem[Wen24]{wenfive}
X.~Wen.
\href{https://doi.org/10.54550/ECA2024V4S1R5}{A symmetric chain decomposition of $L(5,n)$}.
\emph{Enumer. Combin. Appl.} \textbf{4} (2024), no.~1, Article S2R5.

\bibitem[Wen26]{wen}
X.~Wen.
\emph{A symmetric chain decomposition of $L(6,n)$}.
2026. \href{https://arxiv.org/abs/2604.23042}{arXiv:2604.23042}.

\bibitem[Wes80]{west}
D.~B.~West.
\href{https://doi.org/10.1016/S0195-6698(80)80040-0}{A symmetric chain decomposition of $L(4,n)$}.
\emph{European J. Combin.} \textbf{1} (1980), 379--383.

\end{thebibliography}
\end{document}